\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{geometry}
\usepackage[section]{placeins}
\usepackage{float}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{framed}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,fit,backgrounds}
\definecolor{hand}{HTML}{D0E8D0}
\definecolor{lit}{HTML}{D9D9D9}
\definecolor{mainfree}{HTML}{EAF5EA}
\usepackage{hyperref}
\definecolor{linkcolor}{HTML}{0F4F9E}
\hypersetup{
  colorlinks=true, linkcolor=linkcolor, citecolor=linkcolor, urlcolor=linkcolor,
  pdfauthor={Adrien Portier},
  pdftitle={Explicit Two-Sided Bounds and an Integral Formula for the Black-Scholes Implied Volatility and the Generalized Inverse Gaussian Median}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]

\newcommand{\PP}{\mathrm{P}}
\newcommand{\EE}{\mathrm{E}}

\newcommand{\GIG}{\mathrm{GIG}}
\newcommand{\IG}{\mathrm{IG}}
\newcommand{\dd}{\,\mathrm{d}}

\title{Explicit Two-Sided Bounds and an Integral Formula for the\\ Black--Scholes Implied Volatility and the\\ Generalized Inverse Gaussian Median}
\author{Adrien Portier\thanks{Email: \href{mailto:portier.adrien@outlook.com}{portier.adrien@outlook.com}.}}
\date{December 2026}

\newenvironment{mainresult}
  {%
   \MakeFramed{\advance\hsize-\width\FrameRestore}}
  {\endMakeFramed}
\providecommand{\oointerval}[2]{\mathopen{]}#1,#2\mathclose{[}}

\begin{document}

\maketitle

\begin{abstract}
Away from the money, Black--Scholes implied volatility admits no explicit closed-form formula, and the same holds for the median of the generalized inverse Gaussian distribution with index $p\ne0$ (as shown in the companion preprint). We establish constructive representations and certified two-sided enclosures for both quantities. For every strike and every arbitrage-free call price, a single evaluation of the Black--Scholes price at any trial volatility $w>0$ yields both a lower bound $L(w)$ and an upper bound $U(w)$ for the implied volatility, with exact bracket width given by a Kullback--Leibler divergence scaled by the reciprocal vega; iterating this enclosure with an explicit weighting achieves cubic convergence. For the median of the generalized inverse Gaussian distribution $\GIG(p,a,b)$ (including the inverse Gaussian and gamma distributions), we establish an exact contour integral representation on an explicit bounded circle in the right half-plane, together with iterative chord-and-tangent two-sided bounds whose relative error decreases cubically at each step. For the inverse Gaussian distribution, the initial ($n=0$) bounds are optimal rational functions of the parameters with ratio less than $1.003$, and after $n$ steps the relative gap is below $10^{-2\cdot 3^n}$.
\end{abstract}



\section{Introduction}\label{sec:intro}

\subsection{Setting and motivation}\label{subsec:iv}

A \emph{call option} is a contract that gives the holder the right, but not the obligation, to buy an asset at maturity $T$ for a price $K$ fixed today, the \emph{strike}. If the asset price at maturity $T$ is $S_T$, the payoff at maturity is $\max(S_T-K,0)$. In the model of Black and Scholes~\cite{BlackScholes1973}, $S_T=F\,e^{\sigma\sqrt T\,N-\sigma^2T/2}$, where $N$ is a standard normal random variable, $F$ is the forward price of the asset, and $\sigma>0$ is its \emph{volatility}. Let $r$ be the interest rate to maturity $T$, so that one unit of currency at maturity $T$ is worth $e^{-rT}$ today, and let $\Phi$ denote the standard normal distribution function. The option price today is
\begin{equation}\label{eq:bs-usual}
C=e^{-rT}\,\EE\big[\max(S_T-K,0)\big]=e^{-rT}\big(F\,\Phi(d_1)-K\,\Phi(d_2)\big),\qquad
d_{1,2}=\frac{\log(F/K)\pm\frac12\sigma^2T}{\sigma\sqrt T}.
\end{equation}
This formula determines $C$ when volatility $\sigma$ is known. In practice, $C$ is observed in the market along with $F$, $r$, $K$, and $T$, whereas $\sigma$ is not. The value of $\sigma>0$ that solves~\eqref{eq:bs-usual} is the \emph{implied volatility}. It is the standard convention for quoting and comparing option prices, and is routinely computed by numerical inversion. Equation~\eqref{eq:bs-usual} defines implied volatility for any arbitrage-free market price, whether or not the underlying asset actually follows the Black--Scholes model.

Gerhold asked whether the Black--Scholes formula can be inverted in closed form, in the title of~\cite{Gerhold2013}, \emph{Can there be an explicit formula for implied volatility?}, and established a first negative result: as a function of the underlying price, strike, and option price, implied volatility is not $D$-finite. As he noted, non-$D$-finiteness does not exclude all explicit expressions. The companion preprint~\cite{Portier2026nonexistence} shows that the answer is negative within a broad class of formulas that contains all standard special functions.

Three dimensionless combinations of the variables suffice:
\begin{equation}\label{eq:variables}
k\triangleq\log\frac KF,\qquad c\triangleq\frac{e^{rT}C}F,\qquad v\triangleq\sigma\sqrt T .
\end{equation}
Here $k$ is the log-strike (log-moneyness), $c$ is the normalized price in units of $e^{-rT}F$, and $v$ is the total volatility. Equation~\eqref{eq:bs-usual} then becomes
\begin{equation}\label{eq:bs}
c=c_k(v),\qquad\text{where}\qquad c_k(v)\triangleq\Phi\Big(-\frac kv+\frac v2\Big)-e^k\,\Phi\Big(-\frac kv-\frac v2\Big) .
\end{equation}
Every arbitrage-free call option has a unique implied volatility. Indeed, $S_T$ is positive with mean $F$, so $\max(F-K,0)<\EE[\max(S_T-K,0)]<F$; for every strike, the normalized call price satisfies the no-arbitrage bounds
\begin{equation}\label{eq:arbitrage}
\max(0,1-e^k)<c<1 .
\end{equation}
As $v$ increases from $0$ to $\infty$, $c_k(v)$ increases strictly from $\max(0,1-e^k)$ to $1$. Consequently, each admissible price corresponds to a unique total volatility $v>0$, which we denote by $v(k,c)$. The notation of the paper is collected in Table~\ref{tab:notation} at the end of this introduction.

By put--call parity, the call price satisfies $c_{-k}(v)=1-e^{-k}(1-c_k(v))$. Consequently, the relative prices~\eqref{eq:relative} introduced below satisfy the symmetry
\begin{equation}\label{eq:parity}
\bar c_{-k}(v)=\bar c_k(v)\qquad\text{for all }k\in\mathbb R\text{ and }v>0 .
\end{equation}

In the companion preprint~\cite{Portier2026nonexistence}, we prove that neither the Black--Scholes implied volatility away from the money ($K\ne F$) nor the median of the generalized inverse Gaussian distribution with index $p\ne0$ admits an explicit formula in a broad differential-algebraic class containing all standard special functions. The present paper develops the constructive side: certified two-sided bounds that can be refined to arbitrary precision, and an exact integral representation on a bounded circle.

\subsection{Bounds for all strikes and all prices}\label{subsec:ivbounds}

Although no exact formula exists away from the money, arbitrarily tight explicit bounds are available for every call option. Given any trial volatility $w>0$, one compares two prices:
\begin{itemize}
\item the \emph{observed} price $c$, corresponding to the unknown implied volatility $v$;
\item the \emph{computed} price $c_k(w)$, namely the Black--Scholes price~\eqref{eq:bs} at volatility $w$.
\end{itemize}
If the two prices agree, then $w=v$. Otherwise, the discrepancy between $c$ and $c_k(w)$ yields quantitative lower and upper bounds for $v$. For example, when $K=1.2\,F$ and $c=0.05$, evaluating~\eqref{eq:bs} at $w=0.2$ gives $c_k(0.2)=0.021<c$, so $v>0.2$, and Theorem~\ref{thm:iv-bounds} yields $0.263<v<0.301$ (Figure~\ref{fig:newton}); the exact value is $v=0.2876\ldots$

To state the bounds uniformly across all strikes, we rescale the price between its arbitrage limits. By~\eqref{eq:arbitrage}, $c$ lies between $c_{\min}\triangleq\max(0,1-e^k)$ and $1$; its \emph{relative price} is
\begin{equation}\label{eq:relative}
\bar c\triangleq\frac{c-c_{\min}}{1-c_{\min}},\qquad\text{and similarly}\qquad \bar c_k(w)\triangleq\frac{c_k(w)-c_{\min}}{1-c_{\min}}
\end{equation}
is the relative price computed at volatility $w$. Thus $\bar c\in\oointerval{0}{1}$ ranges from $0$ (the lower arbitrage bound) to $1$ (the upper bound). If $K\ge F$, then $\bar c=c$; if $K<F$, then $\bar c=1-e^{-k}(1-c)$ is the price of the put option with the same strike, in units of $e^{-rT}K$. The derivative with respect to $w$, denoted by a prime, takes the simple form
\begin{equation}\label{eq:vega}
\bar c_k'(w)=\frac{c_k'(w)}{1-c_{\min}},\qquad c_k'(w)=\Phi'\Big(-\frac kw+\frac w2\Big)=\frac1{\sqrt{2\pi}}\exp\Big(-\frac12\Big(\frac kw-\frac w2\Big)^2\Big)>0 .
\end{equation}

\begin{mainresult}
\begin{theorem}[Bounds for the implied volatility]\label{thm:iv-bounds}
Let $k=\log(K/F)$ and $c=e^{rT}C/F$, with $\max(0,1-e^k)<c<1$, and let $v$ be the total implied volatility satisfying $c=c_k(v)$, where
\[
c_k(w)\triangleq\Phi\Big(-\frac kw+\frac w2\Big)-e^k\,\Phi\Big(-\frac kw-\frac w2\Big)
\]
is the Black--Scholes price at volatility $w>0$. Let $\bar c$ and $\bar c_k(w)$ be the relative prices,
\[
\bar c\triangleq\frac{c-c_{\min}}{1-c_{\min}},\qquad \bar c_k(w)\triangleq\frac{c_k(w)-c_{\min}}{1-c_{\min}},\qquad c_{\min}\triangleq\max(0,1-e^k);
\]
if $K\ge F$, then $c_{\min}=0$, $\bar c=c$, and $\bar c_k(w)=c_k(w)$. Let $\bar c_k'(w)=\Phi'(-\frac kw+\frac w2)/(1-c_{\min})$ denote the derivative with respect to $w$, and put
\begin{equation}\label{eq:LU}
L(w)\triangleq w+\frac{\bar c_k(w)}{\bar c_k'(w)}\,\log\frac{\bar c}{\bar c_k(w)},\qquad
U(w)\triangleq w+\frac{1-\bar c_k(w)}{\bar c_k'(w)}\,\log\frac{1-\bar c_k(w)}{1-\bar c} .
\end{equation}
\begin{enumerate}
\item[\textup{(i)}] For every $w>0$,
\[
L(w)\le v\le U(w),
\]
with equality if and only if $w=v$. The width of this interval is
\begin{equation}\label{eq:KL}
U(w)-L(w)=\frac1{\bar c_k'(w)}\bigg(\bar c_k(w)\log\frac{\bar c_k(w)}{\bar c}+\big(1-\bar c_k(w)\big)\log\frac{1-\bar c_k(w)}{1-\bar c}\bigg).
\end{equation}
\item[\textup{(ii)}] Let $w_0\triangleq d+\sqrt{d^2+2|k|}$, where $d\triangleq\Phi^{-1}\Big(\dfrac{\bar c\,(\bar c+e^{|k|})}{2\bar c+e^{|k|}-1}\Big)$. Then $w_0\le v$. Put $v_0^-=w_0$, $v_0^+=\infty$, and for $n\ge1$
\begin{equation}\label{eq:iv-steps}
v_n^-\triangleq\max\big(v_{n-1}^-,\,L(w_{n-1})\big),\qquad v_n^+\triangleq\min\big(v_{n-1}^+,\,U(w_{n-1})\big),
\end{equation}
where $w_n$ is any point of the interval $[v_n^-,v_n^+]$. Then $v_n^-\le v\le v_n^+$ for all $n$, and both $v_n^-$ and $v_n^+$ converge to $v$.
\item[\textup{(iii)}] For $w>0$ let
\begin{equation}\label{eq:theta}
\eta(w)\triangleq\bar c_k(w)\bigg(1+\big(1-\bar c_k(w)\big)\frac{d_1d_2}{w\,\bar c_k'(w)}\bigg),\qquad d_{1,2}\triangleq-\frac kw\pm\frac w2 .
\end{equation}
Then $0<\eta(w)<1$. Take $w_n$ to be the point of $[v_n^-,v_n^+]$ closest to the weighted average $\eta(w)L(w)+(1-\eta(w))\,U(w)$ evaluated at $w=w_{n-1}$. Then there exists a constant $A$, depending only on $k$ and $c$, such that $|w_n-v|\le A\,|w_{n-1}-v|^3$ for all $n\ge1$.
\end{enumerate}
\end{theorem}
\end{mainresult}

Each step requires one evaluation of the Black--Scholes price, so $n$ counts the number of price evaluations. The width in~(i) is a certified error for every $n$. Part~(iii) describes the behavior for large $n$ only, since the constant $A$ is not computed: the number of exact digits then roughly triples at each step. For any fixed $n$ the bounds $v_n^-$ and $v_n^+$ are explicit functions of $c$ and of $k$. At the money ($K=F$), we already have $w_0=v$. Across all numerical tests in Section~\ref{subsec:illus-iv}, regardless of strike and price, the relative width $(v_n^+-v_n^-)/v_n^-$ is less than $2.1\,\%$ for $n=2$, less than $10^{-3}\,\%$ for $n=3$, and less than $10^{-13}\,\%$ for $n=4$.

\begin{remark}\label{rem:iv-kl}
The bracket width~\eqref{eq:KL} admits a direct probabilistic and information-theoretic interpretation. Under the representation~\eqref{eq:schadner} below, $\bar c$ and $\bar c_k(w)$ are cumulative probabilities in $\oointerval{0}{1}$, and the parenthetical expression in~\eqref{eq:KL} is the Kullback--Leibler divergence
\[
D_{\mathrm{KL}}\big(\bar c_k(w)\,\|\,\bar c\big)
=\bar c_k(w)\log\frac{\bar c_k(w)}{\bar c}+\big(1-\bar c_k(w)\big)\log\frac{1-\bar c_k(w)}{1-\bar c}
\le\frac{\big(\bar c_k(w)-\bar c\big)^2}{\bar c(1-\bar c)}
\]
between the Bernoulli distributions with parameters $\bar c_k(w)$ and $\bar c$, scaled by the reciprocal normalized vega $1/\bar c_k'(w)$. Geometrically (Figure~\ref{fig:newton}), $L(w)$ and $U(w)$ are simultaneous Newton steps for the strictly concave equation $\log\bar c_k(v)=\log\bar c$ and the strictly convex equation $-\log(1-\bar c_k(v))=-\log(1-\bar c)$. Because concavity and convexity hold globally on $\oointerval{0}{\infty}$, the interval $[L(w),U(w)]$ certifies the exact implied volatility from any trial value $w>0$, including the output of another solver, and~\eqref{eq:KL} is an \emph{a posteriori} error bound. Moreover, the opposing curvatures give the quadratic Newton errors of $L(w)$ and $U(w)$ opposite signs; weighting them by $\eta(w)\in\oointerval{0}{1}$ from~\eqref{eq:theta} cancels the $O((w-v)^2)$ term and produces cubic convergence.
\end{remark}

\begin{figure}[!htb]
\centering
\includegraphics[width=.95\textwidth]{figures/fig_newton.pdf}
\caption{Certified bounds for $K=1.2\,F$ and observed price $c=0.05$, obtained from a single trial volatility $w=0.2$. Left: $\log c_k$ is strictly concave, so its tangent at $w$ (orange) lies above the curve and reaches the observed price too early, at $L(w)$. Right: $-\log(1-c_k)$ is strictly convex, so its tangent lies below the curve and reaches the observed price too late, at $U(w)$. Here $K>F$, so $\bar c_k=c_k$.}
\label{fig:newton}
\end{figure}

\subsection{The generalized inverse Gaussian distribution}\label{subsec:gig}

The generalized inverse Gaussian distribution $\GIG(p,a,b)$, with $p\in\mathbb{R}$ and $a,b>0$, has density
\begin{equation}\label{eq:density}
f(x)\triangleq\frac{1}{Z}\,x^{p-1}\exp\Big(-\frac12\Big(ax+\frac bx\Big)\Big),\qquad x>0,\qquad
Z\triangleq2\Big(\frac ba\Big)^{p/2}K_p\big(\sqrt{ab}\big),
\end{equation}
where $K_p$ is the modified Bessel function of the second kind; see J{\o}rgensen~\cite{Jorgensen1982}. The family includes the inverse Gaussian distribution $\IG(\mu,\lambda)=\GIG(-\frac12,\lambda/\mu^2,\lambda)$ (with mean $\mu$ and shape $\lambda$), the reciprocal inverse Gaussian distribution ($p=\frac12$), the hyperbola distribution ($p=0$), and the limiting cases $b=0$ ($p>0$, gamma distribution of shape $p$) and $a=0$ ($p<0$, inverse gamma distribution of shape $-p$).

The mode and mean of $X\sim\GIG(p,a,b)$ are
\begin{equation}\label{eq:mean}
\text{mode}=\frac{p-1+\sqrt{(p-1)^2+ab}}a,\qquad
\EE[X]=\sqrt{\frac ba}\;\frac{K_{p+1}(\sqrt{ab})}{K_p(\sqrt{ab})} .
\end{equation}
For $p=0$, symmetry gives the median $\sqrt{b/a}$. For $s>0$, $sX\sim\GIG(p,a/s,sb)$, so the quantile of order $\alpha$ of $\GIG(p,a,b)$ is
\begin{equation}\label{eq:scale}
\sqrt{b/a}\;X_{p,\alpha}(\omega),\qquad \omega=\sqrt{ab},
\end{equation}
where $X_{p,\alpha}(\omega)$ is the quantile of order $\alpha$ of $\GIG(p,\omega,\omega)$.

As a function of total variance $v^2$, the Black--Scholes price is the distribution function of a last passage time of Brownian motion with drift; see Bentata and Yor~\cite{BentataYor2008} and Madan, Roynette, and Yor~\cite{MadanRoynetteYor2008}. As observed by Schadner~\cite{Schadner2026a}, implied volatility is therefore a quantile of an inverse Gaussian distribution: for any strike $K\ne F$, if $Y\sim\IG(1,|k|/2)$, then
\begin{equation}\label{eq:schadner}
\PP\Big(\frac1Y\le\frac{v^2}{2|k|}\Big)=\bar c_k(v) .
\end{equation}
In particular, the results below for the inverse Gaussian median apply directly to implied volatility at relative price $\bar c=\frac12$.

\subsection{Summary of the results and plan of the paper}\label{subsec:summary}

Table~\ref{tab:results} summarizes our bounds and integral representations alongside the existing literature. Figure~\ref{fig:structure} shows the logical dependencies of the proofs.

\begin{table}[!htb]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.4cm} >{\raggedright\arraybackslash}p{4.2cm} >{\raggedright\arraybackslash}p{7.0cm}@{}}
\toprule
Quantity & Integral representation & Bounds \\
\midrule[\heavyrulewidth]
Black--Scholes implied volatility $v(k,c)$ ($K\ne F$) & Unbounded contour (Schadner~\cite{Schadner2026b}); bounded circle for the prices~\eqref{eq:price-range} (Corollary~\ref{cor:orders}). & Fixed bounds (Tehranchi~\cite{Tehranchi2016}; Choi, Huh, and Su~\cite{ChoiHuhSu2024}); lower iterations (\cite{ChoiHuhSu2024}, Le~Floc'h~\cite{LeFloch2026}). Two-sided bounds from one evaluation, cubic convergence (Theorem~\ref{thm:iv-bounds}). \\
\midrule
Median $m$ of $\GIG(p,a,b)$ ($p\ne0$, $a>0$, $b>0$) & Unbounded contour (Schadner~\cite{Schadner2026b}); bounded circle (Theorem~\ref{thm:exact}). & $\psi(p-\frac13)<m<\psi(p)$ for $p>\frac13$; $\psi(p)<m<\psi(p+\frac13)$ for $p<-\frac13$; arbitrarily tight after $n$ steps (Theorem~\ref{thm:gig-bounds}). \\
\addlinespace
Inverse Gaussian $\IG(\mu,\lambda)$ ($p=-\frac12$) & Unbounded contour (Schadner~\cite{Schadner2026b}); bounded circle using $\Phi$ only~\eqref{eq:exact-ig}. & Optimal rational bounds $\frac1\mu+\frac{\rho_-}\lambda<\frac1m<\frac1\mu+\frac{\rho_+}\lambda$ (ratio $<1.003$); after $n$ steps, ratio $<1+10^{-2\cdot3^n}$ (Theorem~\ref{thm:ig-bounds}). \\
\addlinespace
Gamma, shape $p>0$ ($b=0$, $a=2$) & Unbounded contour (Schadner~\cite{Schadner2026b}); bounded circle (Theorem~\ref{thm:exact}). & $p-\frac13<m<p$ (Chen and Rubin~\cite{ChenRubin1986}); sharper fixed bounds (\cite{BergPedersen2006,GauntMerkle2021,Lyon2023}). For $p>\frac13$, arbitrarily tight after $n$ steps (Theorem~\ref{thm:gig-bounds}). \\
\bottomrule
\end{tabular}
\caption{Overview of the bounds and integral representations alongside the existing literature. Here $\psi(q)=\frac1a\big(q+\sqrt{q^2+ab}\big)$, and $\rho_-$, $\rho_+$ are the rational functions of $\lambda/\mu$ in Theorem~\ref{thm:ig-bounds}.}
\label{tab:results}
\end{table}

\begin{figure}[!htb]
\centering
\resizebox{.92\textwidth}{!}{
\begin{tikzpicture}[
  font=\fontsize{8.3}{10.1}\selectfont,
  execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000\thinmuskip=3mu\medmuskip=4mu\thickmuskip=5mu},
  box/.style={draw=black!50, rounded corners=3pt, align=center, inner sep=3.5pt, minimum height=10mm, text width=42mm},
  analytic/.style={box, fill=green!12!white},
  result/.style={box, draw=black, very thick, fill=green!7!white},
  dependency/.style={-{Stealth[length=2mm]}, black!65, thick, rounded corners=3pt},
  heading/.style={font=\bfseries\fontsize{8.5}{10}\selectfont, text=black!65},
  panel/.style={draw=black!40, rounded corners=4pt, inner sep=6pt, fill=black!2}
]

\node[heading] at (0.0,1.6) {Initial enclosure};
\node[heading] at (5.2,1.6) {Key steps};
\node[heading] at (10.4,1.6) {Main results};

\node[analytic] (conc) at (5.2,0.5) {\textbf{Concavity and convexity}\\
  in the volatility\\
  Lemma~\ref*{lem:mills}, Proposition~\ref*{prop:concave}};
\node[analytic] (loc) at (0.0,-1.6) {\textbf{Location of the median}\\
  An explicit interval\\
  Proposition~\ref*{prop:loc}};
\node[analytic] (disc) at (5.2,-1.2) {\textbf{A single zero in the disk}\\
  Argument principle\\
  Lemmas~\ref*{lem:arg} and~\ref*{lem:disc}};
\node[analytic] (step) at (5.2,-2.9) {\textbf{Chord and tangent}\\
  First interval of the iteration\\
  Lemma~\ref*{lem:step}};

\node[result] (Tiv) at (10.4,0.5) {\textbf{Implied volatility bounds}\\
  Cubic convergence\\
  Theorem~\ref*{thm:iv-bounds}};
\node[result] (Texact) at (10.4,-1.2) {\textbf{Integral formulas}\\
  for the median\\
  Theorem~\ref*{thm:exact}, (\ref*{eq:exact-ig})};
\node[result] (Tmed) at (10.4,-2.9) {\textbf{Bounds of the median}\\
  Cubic convergence\\
  Theorems~\ref*{thm:ig-bounds} and~\ref*{thm:gig-bounds}};

\begin{scope}[on background layer]
  \node[panel, fit=(Tiv)(Texact)(Tmed)] {};
  \draw[dependency] (conc) -- (Tiv);
  \draw[dependency] (loc.east) -- ++(0.35,0) |- (disc.west);
  \draw[dependency] (loc.east) -- ++(0.35,0) |- (step.west);
  \draw[dependency] (disc) -- (Texact);
  \draw[dependency] (step) -- (Tmed);
  \draw[dependency] (Tmed) -- (Texact);
\end{scope}
\end{tikzpicture}}
\caption{Structure of the proofs. Each arrow points from a statement to a result whose proof uses it.}
\label{fig:structure}
\end{figure}

Section~\ref{sec:ivproof} proves Theorem~\ref{thm:iv-bounds} using two elementary inequalities for the normal Mills ratio. Section~\ref{sec:exact} establishes the circular contour representation for the median of $\GIG(p,a,b)$ and its inverse Gaussian specialization. Section~\ref{sec:bounds} proves the chord-and-tangent two-sided bounds and their cubic convergence rates. Section~\ref{sec:illus} presents numerical illustrations and comparisons with existing bounds; it is not used in any proof. Appendix~\ref{app:complex} reviews the basic complex-analytic facts (isolated zeros and Cauchy's integral formula) used in Section~\ref{sec:exact}.

\subsection{Related results}\label{subsec:known}

\emph{Bounds for the implied volatility.} Tehranchi~\cite{Tehranchi2016} established bounds involving only $\Phi$, $\Phi^{-1}$, and elementary functions, and Choi, Huh, and Su~\cite{ChoiHuhSu2024} sharpened them; the initial point $w_0$ in Theorem~\ref{thm:iv-bounds} is one of their lower bounds. Choi, Huh, and Su proved the concavity of $\log c_k$ for $K\ge F$ and applied it in Newton's method. Le~Floc'h~\cite{LeFloch2026} proved both the concavity of $\log c_k$ and the convexity of $-\log(1-c_k)$ and used them in higher-order root-finders; Proposition~\ref{prop:concave} below gives a concise Mills-ratio proof of both properties. In those two papers, the iterates increase toward $v$, yielding lower bounds. Here both functions are applied simultaneously from any trial point, yielding two-sided enclosures with exact width~\eqref{eq:KL}. Those papers and J\"ackel~\cite{Jackel2015} aim at fast numerical evaluation, whereas we aim at certified enclosures.

\emph{Median of the gamma and related distributions.} For the median $m_p$ of the gamma distribution with shape $p$ and unit scale, Chen and Rubin~\cite{ChenRubin1986} proved that $p-\frac13<m_p<p$. Their conjecture on the monotonicity of $m_p-p$ was proved by Alm~\cite{Alm2003} and Alzer~\cite{Alzer2005}, and extended to real $p$ by Berg and Pedersen~\cite{BergPedersen2006,BergPedersen2008}; Choi~\cite{Choi1994} studied the asymptotic expansion. Two sharper upper bounds are known:
\begin{equation}\label{eq:gamma-upper}
m_p<p\,e^{-1/(3p)}\quad(p>0),\qquad\qquad m_p<p-1+\log2\quad(p>1).
\end{equation}
The first is due to Berg and Pedersen~\cite{BergPedersen2006}, and the second to Gaunt and Merkle~\cite{GauntMerkle2021}, extending Choi~\cite{Choi1994} from integer shapes. Lyon~\cite{Lyon2023} proved
\begin{equation}\label{eq:lyon}
2^{-1/p}\Big(\log2-\frac13+p\Big)<m_p<2^{-1/p}\big(e^{-\gamma}+p\big)\qquad(p>0),
\end{equation}
where $\gamma$ is Euler's constant, confirming his conjecture in~\cite{Lyon2021}; see also~\cite{Lyon2026}. Those bounds avoid the incomplete gamma function, whereas the iterates of Theorem~\ref{thm:gig-bounds} evaluate it in exchange for a bracket width that shrinks to zero as $n$ grows. Proposition~\ref{prop:loc} below extends the theorem of Chen and Rubin to the generalized inverse Gaussian family with a short proof. Gaunt and Merkle~\cite{GauntMerkle2021} and Gaunt and Ouimet~\cite{GauntOuimet2026} study the median of the generalized hyperbolic distribution, for which the generalized inverse Gaussian is the mixing distribution. For numerical computation of inverse Gaussian quantiles, see Giner and Smyth~\cite{GinerSmyth2016}.

\subsection{Notation}\label{subsec:notation}

Table~\ref{tab:notation} collects the notation used across multiple sections; symbols used only locally are defined where they appear. The sign $\triangleq$ denotes equality by definition.

\begin{table}[!htb]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.5cm} >{\raggedright\arraybackslash}p{11.6cm}@{}}
\toprule
\multicolumn{2}{@{}l}{\textbf{Options}} \\
\midrule
$K,\ T,\ C$ & strike, maturity, and price of the call option \\
$F,\ r$ & forward price of the asset and interest rate to maturity $T$ \\
$\sigma$ & volatility of the asset \\
$k=\log(K/F)$ & log-strike (log-moneyness); $k=0$ corresponds to $K=F$ \\
$c=e^{rT}C/F$ & observed normalized price, in units of $e^{-rT}F$ \\
$v=v(k,c)=\sigma\sqrt T$ & total implied volatility: the unique $v>0$ solving $c_k(v)=c$ \\
$w$ & arbitrary trial volatility $w>0$ at which the price is evaluated \\
$c_k(w)$ & Black--Scholes price~\eqref{eq:bs} at volatility $w$, in units of $e^{-rT}F$ \\
$c_{\min}=\max(0,1-e^k)$ & lower arbitrage bound for strike $k$ \\
$\bar c,\ \bar c_k(w)$ & relative prices~\eqref{eq:relative}, lying in $\oointerval{0}{1}$ \\
$L(w),\ U(w)$ & lower and upper bounds~\eqref{eq:LU} for $v$ \\
\midrule
\multicolumn{2}{@{}l}{\textbf{Probability}} \\
\midrule
$\PP,\ \EE$ & probability, expectation \\
$\Phi,\ \Phi^{-1}$ & standard normal distribution function and its inverse \\
$\GIG(p,a,b)$ & generalized inverse Gaussian distribution with density~\eqref{eq:density} \\
$\IG(\mu,\lambda)$ & inverse Gaussian distribution with mean $\mu$ and shape $\lambda$, i.e., $\GIG(-\frac12,\lambda/\mu^2,\lambda)$ \\
$m$ & median (quantile of order $\frac12$) \\
$X_{p,\alpha}(\omega)$ & quantile of order $\alpha$ of $\GIG(p,\omega,\omega)$; usually $\omega=\sqrt{ab}$ \\
$u$ & $\lambda/\mu$ for the inverse Gaussian distribution, $|k|/2$ for an option \\
$\psi(q)$ & $\frac1a\big(q+\sqrt{q^2+ab}\big)$; for example, $\psi(p-1)$ is the mode of $\GIG(p,a,b)$ \\
\bottomrule
\end{tabular}
\caption{Notation.}
\label{tab:notation}
\end{table}

\section{Bounds for the implied volatility: proofs}\label{sec:ivproof}

This section proves Theorem~\ref{thm:iv-bounds}. The argument is elementary, relying only on the put--call symmetry~\eqref{eq:parity} and two inequalities for the normal Mills ratio. Let $\phi=\Phi'$ denote the standard normal density, and let
\[
M(t)\triangleq\frac{\Phi(-t)}{\phi(t)},\qquad t\in\mathbb R,
\]
be the \emph{Mills ratio}. It is positive and satisfies $M'(t)=t\,M(t)-1$, since $\phi'(t)=-t\,\phi(t)$.

\subsection{Two inequalities}

Expressing the Black--Scholes call price and its vega in terms of the Mills ratio reduces both the log-concavity estimates of Proposition~\ref{prop:concave} and the validity of the initial lower bound $w_0$ to two elementary properties of $M(t)$. We record them first, together with a brief self-contained proof (cf.\ Birnbaum~\cite{Birnbaum1942} and Sampford~\cite{Sampford1953}).

\begin{lemma}\label{lem:mills}
\begin{enumerate}
\item[\textup{(1)}] For $t>0$, $\ 1-\dfrac1{t^2}<t\,M(t)<1$.
\item[\textup{(2)}] For $t>0$, the function $R(t)=M(t)\,M(-t)$ is increasing.
\end{enumerate}
\end{lemma}

\begin{proof}
Substituting $x=t+s$ in the integral of $\phi(x)$ over $\oointerval{t}{\infty}$ yields $M(t)=\int_0^\infty e^{-ts-s^2/2}\dd s$. For $t>0$, this is strictly less than $\int_0^\infty e^{-ts}\dd s=\frac1t$.

Let $h(t)=\frac12\big(\sqrt{t^2+4}-t\big)$ for $t\in\mathbb R$, the positive root of $h^2+th=1$, which satisfies $h'=-h/\sqrt{t^2+4}$. We claim that $M>h$. Since $1-th=h^2$,
\[
(h-M)'-t\,(h-M)=h'-th+1=h\Big(h-\frac1{\sqrt{t^2+4}}\Big)>0,
\]
because $h=2/(\sqrt{t^2+4}+t)$ and $\sqrt{t^2+4}>t$. Hence $e^{-t^2/2}(h-M)$ is strictly increasing and tends to $0$ as $t\to\infty$, forcing $h-M<0$.

(1) For $t>0$, we obtain $1-t\,M(t)<1-t\,h(t)=h(t)^2<\frac1{t^2}$, since $h(t)<\frac1t$.

(2) Set $H=1/M$. Because $s\mapsto s^2+ts$ is increasing for $s\ge h(t)$, $M>h$ implies $M^2+tM>1$, that is,
\[
H'(t)=\frac{1-t\,M(t)}{M(t)^2}<1\qquad\text{for all }t\in\mathbb R.
\]
Therefore $H(t)-H(-t)=\int_{-t}^tH'(s)\dd s<2t$ for $t>0$, and
\[
\frac{R'(t)}{R(t)}=\frac{M'(t)}{M(t)}-\frac{M'(-t)}{M(-t)}=\big(t-H(t)\big)-\big(-t-H(-t)\big)=2t-\big(H(t)-H(-t)\big)>0 .\qedhere
\]
\end{proof}

\subsection{The price and the Mills ratio}

We first reduce to the case $k\ge0$. By~\eqref{eq:parity}, the relative price is invariant under $k\mapsto -k$: $\bar c_k=\bar c_{-k}$, and hence $\bar c=\bar c_k(v)=\bar c_{-k}(v)$. All quantities in Theorem~\ref{thm:iv-bounds} depend only on $\bar c$, $\bar c_k$, and $|k|$ (for $\eta$, observe that $d_1d_2=\frac{k^2}{w^2}-\frac{w^2}4$), so the case $k<0$ follows immediately from $-k>0$. For $k\ge0$, we have $\bar c=c$ and $\bar c_k=c_k$.

Assume henceforth that $k\ge0$. For $v>0$, set
\begin{equation}\label{eq:ab}
a=-\frac kv+\frac v2,\qquad b=\frac kv+\frac v2,
\end{equation}
so that $a=d_1$ and $b=-d_2$. Then $b\ge|a|$, $b>0$, and
\[
a+b=v,\qquad b^2-a^2=2k,\qquad \phi(a)=e^k\,\phi(b),\qquad a'=\frac bv,\quad b'=\frac av,
\]
where a prime denotes differentiation with respect to $v$. By~\eqref{eq:bs}, $c_k=\Phi(a)-e^k\,\Phi(-b)$ and $1-c_k=\Phi(-a)+e^k\,\Phi(-b)$. Rewriting in terms of the Mills ratio gives
\begin{equation}\label{eq:mills-price}
c_k(v)=\phi(a)\,\big(M(-a)-M(b)\big),\qquad 1-c_k(v)=\phi(a)\,\big(M(a)+M(b)\big).
\end{equation}
Moreover, $c_k'(v)=\phi(a)\,a'+e^k\,\phi(b)\,b'=\phi(a)\,(a'+b')=\phi(a)$, recovering~\eqref{eq:vega}.

The next proposition is known: concavity was proved by Choi, Huh, and Su~\cite{ChoiHuhSu2024}, and both assertions by Le~Floc'h~\cite{LeFloch2026}. We include a short Mills-ratio proof because the derivative identities~\eqref{eq:m1m2} are reused in establishing cubic convergence below.

\begin{proposition}\label{prop:concave}
On $\oointerval{0}{\infty}$, the function $v\mapsto\log c_k(v)$ is strictly concave, and the function $v\mapsto-\log\big(1-c_k(v)\big)$ is strictly convex.
\end{proposition}

\begin{proof}
The derivatives of these two functions are $c_k'/c_k$ and $c_k'/(1-c_k)$. By~\eqref{eq:mills-price}, their reciprocals are
\[
m_1(v)=M(-a)-M(b),\qquad m_2(v)=M(a)+M(b).
\]
It therefore suffices to show that $m_1$ is strictly increasing and $m_2$ strictly decreasing. Using $M'(t)=tM(t)-1$, $a'=\frac bv$, and $b'=\frac av$, we obtain
\begin{equation}\label{eq:m1m2}
m_1'=1+\frac{ab}v\,\big(M(-a)-M(b)\big),\qquad
m_2'=\frac{ab}v\,\big(M(a)+M(b)\big)-1 .
\end{equation}

\emph{First function.} We have $m_1>0$ and $b>0$. If $a\ge0$, then $m_1'\ge1$. If $a<0$, put $\alpha=-a$, so $0<\alpha<b$ since $a+b=v>0$. By Lemma~\ref{lem:mills}(1),
\[
M(\alpha)-M(b)=\int_\alpha^b\big(1-t\,M(t)\big)\dd t<\int_\alpha^b\frac{\mathrm dt}{t^2}=\frac{b-\alpha}{\alpha b}=\frac v{\alpha b} .
\]
Hence $m_1'>1-1=0$.

\emph{Second function.} If $a\le0$, then $m_2'\le-1$. If $a>0$, then $M(a)<\frac1a$ and $M(b)<\frac1b$ by Lemma~\ref{lem:mills}(1), so $m_2'<\frac{ab}v\big(\frac1a+\frac1b\big)-1=0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:iv-bounds}}

\emph{Part} (i). A concave function lies below its tangent lines. Applying this to $\log c_k$ at $w$ yields
\[
\log c=\log c_k(v)\le\log c_k(w)+\frac{c_k'(w)}{c_k(w)}\,(v-w),
\]
which rearranges to $v\ge L(w)$. Similarly, the convex function $-\log(1-c_k)$ lies above its tangent at $w$, giving $v\le U(w)$. Because concavity and convexity are strict, equality holds if and only if $w=v$. Subtracting the two expressions in~\eqref{eq:LU} gives~\eqref{eq:KL}.

\emph{The initial point.} We show that $w_0\le v$. The map $a\mapsto a+\sqrt{a^2+2k}$ is nondecreasing, and $v=a+\sqrt{a^2+2k}$ by~\eqref{eq:ab} with $a=d_1$. It thus suffices to check that $a\ge d$, that is,
\[
\Phi(a)\ge\frac{c\,(c+e^k)}{2c+e^k-1},\qquad\text{or equivalently,}\qquad (1-c)\,(e^k+c-1)\ge\Phi(-a)\,(e^k+2c-1) .
\]
Put $P=\Phi(a)$, $Q=\Phi(-a)$, $B=e^k\Phi(-b)$, and $B'=e^k\Phi(b)$. Then $1-c=Q+B$, $e^k+c-1=B'-Q$, and $e^k+2c-1=(B'-Q)+(P-B)$. Expanding both sides reduces the inequality to $BB'\ge PQ$. Since $e^k\phi(b)=\phi(a)$,
\[
BB'=\phi(a)^2\,M(b)\,M(-b),\qquad PQ=\phi(a)^2\,M(a)\,M(-a),
\]
and $BB'\ge PQ$ follows from Lemma~\ref{lem:mills}(2), because $R$ is even and $b\ge|a|$.

\emph{Part} (ii). By~(i) and the preceding paragraph, every interval $[v_n^-,v_n^+]$ contains $v$. Since these intervals are nested, $v_n^-$ and $v_n^+$ converge to limits $\ell^-\le v\le\ell^+$. All iterates $w_n$ lie in the compact interval $[w_0,U(w_0)]$. Let $w_*$ be the limit of a convergent subsequence of $(w_n)$; then $\ell^-\le w_*\le\ell^+$. From~\eqref{eq:iv-steps}, $L(w_n)\le v_{n+1}^-\le\ell^-$ and $U(w_n)\ge v_{n+1}^+\ge\ell^+$, so passing to the limit gives $L(w_*)\le\ell^-$ and $U(w_*)\ge\ell^+$. If $w_*<v$, then $c_k(w_*)<c$, so~\eqref{eq:LU} implies $L(w_*)>w_*$, giving $w_*<L(w_*)\le\ell^-\le w_*$, a contradiction. Likewise, $w_*>v$ yields $w_*>U(w_*)\ge\ell^+\ge w_*$. Hence $w_*=v$, whence $v=L(v)\le\ell^-$ and $v=U(v)\ge\ell^+$, proving $\ell^-=\ell^+=v$.

\emph{Part} (iii). Write $\eta=\eta(w)$ and check first that $0<\eta<1$. Let $a,b$ correspond to $w$, so $d_1d_2=-ab$. By~\eqref{eq:mills-price}, $c_k(w)=\phi(a)\,m_1$, $1-c_k(w)=\phi(a)\,m_2$, and $c_k'(w)=\phi(a)$; hence~\eqref{eq:m1m2} gives
\begin{align*}
\eta&=c_k(w)\Big(1-\frac{ab}w\,m_2\Big)=-c_k(w)\,m_2'>0,\\
1-\eta&=\big(1-c_k(w)\big)\Big(1+\frac{ab}w\,m_1\Big)=\big(1-c_k(w)\big)\,m_1'>0 ,
\end{align*}
where the second identity uses $c_k(w)+(1-c_k(w))=1$ and $c_k(w)\,m_2=(1-c_k(w))\,m_1$.

Now let $w\to v$ and put $e=w-v$. For any strictly increasing smooth function $G$ with $G(v)=0$, Taylor's formula gives
\begin{equation}\label{eq:taylor}
w-\frac{G(w)}{G'(w)}=v+\frac{G''(w)}{2\,G'(w)}\,e^2+O(e^3).
\end{equation}
For $G=\log(c_k/c)$, the left-hand side is $L(w)$ and $G''/G'=-m_1'/m_1$ (since $G'=1/m_1$). For $G=-\log\frac{1-c_k}{1-c}$, it is $U(w)$ and $G''/G'=-m_2'/m_2$. Therefore
\[
\eta L(w)+(1-\eta)\,U(w)-v=-\frac{e^2}2\Big(\eta\,\frac{m_1'}{m_1}+(1-\eta)\,\frac{m_2'}{m_2}\Big)+O(e^3),
\]
where the bracket equals $m_1'm_2'\,\Big(\!-\frac{c_k(w)}{m_1}+\frac{1-c_k(w)}{m_2}\Big)=m_1'm_2'\,\big(-\phi(a)+\phi(a)\big)=0$. The left-hand side is analytic on $\oointerval{0}{\infty}$ and vanishes to order at least $3$ at $w=v$, so its modulus is bounded by $A\,|w-v|^3$ on the compact interval $[w_0,U(w_0)]$ for a constant $A$ depending only on $k$ and $c$. Finally, projecting a point onto a closed interval containing $v$ cannot increase its distance to $v$. \qed

\section{An exact integral formula for the median}\label{sec:exact}

\subsection{The formula}\label{subsec:thm-exact}

A parameter-dependent integral whose integrand depends on the parameters lies outside the class of explicit functions considered in~\cite{Portier2026nonexistence}. Allowing such integrals makes exact representations possible: Schadner~\cite{Schadner2026b} derived integral formulas for the quantiles of many distributions, including the gamma and generalized inverse Gaussian distributions, and for implied volatility, using unbounded contours in the complex plane. For the median, we obtain an exact representation on a bounded circle whose center and radius are given explicitly in terms of the parameters.

\begin{mainresult}
\begin{theorem}[Integral formula for the median]\label{thm:exact}
Let $X\sim\GIG(p,a,b)$ with $p>0$, $a>0$, and $b\ge0$; the case $b=0$ is the gamma distribution. Let $f$ be its density~\eqref{eq:density} and $F_X(x)=\int_0^xf(s)\dd s$ its distribution function, which extends analytically to complex $x$ with $\operatorname{Re}x>0$. For $q\in\mathbb R$, put
\begin{equation}\label{eq:T}
\psi(q)\triangleq\frac{q+\sqrt{q^2+ab}}a .
\end{equation}
Let $\mathcal C$ be the circle in the complex plane having the segment $[\psi(p-1),\psi(p+\frac12)]$ as diameter. The median of $X$ is
\begin{equation}\label{eq:exact}
m=\oint_{\mathcal C}\frac{x\dd x}{F_X(x)-\frac12}\bigg/\oint_{\mathcal C}\frac{\mathrm dx}{F_X(x)-\frac12}
=x_{\mathcal C}+\varrho\;\frac{\displaystyle\int_0^\pi\operatorname{Re}\frac{e^{2i\vartheta}}{F_X(x_{\mathcal C}+\varrho e^{i\vartheta})-\frac12}\dd\vartheta}{\displaystyle\int_0^\pi\operatorname{Re}\frac{e^{i\vartheta}}{F_X(x_{\mathcal C}+\varrho e^{i\vartheta})-\frac12}\dd\vartheta},
\end{equation}
where $x_{\mathcal C}$ and $\varrho$ denote the center and radius of $\mathcal C$.
\end{theorem}
\end{mainresult}

The case $p<0$ follows from $1/X\sim\GIG(-p,b,a)$. Note that $\psi(p-1)$ is the mode by~\eqref{eq:mean}. For the inverse Gaussian distribution, an even simpler circle suffices and only $\Phi$ and elementary functions enter. Put $u=\lambda/\mu$ and
\begin{equation}\label{eq:G}
G_u(z)\triangleq\Phi\Big(\frac{z-u}{\sqrt z}\Big)-e^{2u}\,\Phi\Big(-\frac{z+u}{\sqrt z}\Big)-\frac12 ;
\end{equation}
then the median of $\IG(\mu,\lambda)$ is
\begin{equation}\label{eq:exact-ig}
m=\frac\lambda{z},\qquad
z=u+\frac12+\frac12\;\frac{\displaystyle\int_0^\pi\operatorname{Re}\big\{e^{2i\vartheta}/G_u(z_\vartheta)\big\}\dd\vartheta}{\displaystyle\int_0^\pi\operatorname{Re}\big\{e^{i\vartheta}/G_u(z_\vartheta)\big\}\dd\vartheta},\qquad
z_\vartheta=u+\frac{1+e^{i\vartheta}}2 .
\end{equation}

\begin{figure}[!htb]
\centering
\includegraphics[width=.97\textwidth]{figures/fig_circle.pdf}
\caption{Domain coloring for the circular integral formula: hue encodes the complex argument (all hues meet at a zero), and white curves show modulus level lines. Left: $F_X-\frac12$ for the gamma distribution with shape $p=3$. Right: $G_u$ for the inverse Gaussian distribution with $u=\lambda/\mu=1$. In each panel, the explicit circle encloses a single zero, which determines the median.}
\label{fig:circle}
\end{figure}

Notice that the integrand contains the distribution function $F_X$, which is itself an integral whenever $p\ne\pm\frac12$. Indeed, a single integral cannot suffice: let $h(s,\omega)$ be a holonomic function of two variables (for example, a product of algebraic functions and exponentials of rational functions). By Zeilberger's theorem~\cite{Zeilberger1990}, an integral $\int_\gamma h(s,\omega)\dd s$ over a fixed path satisfies a linear differential equation in $\omega$ with polynomial coefficients, provided one may differentiate under the integral sign with vanishing boundary terms. Any such integral belongs to the explicit class of~\cite{Portier2026nonexistence}, and hence cannot equal $X_{p,\alpha}$ for $p\ne0$.

Contour representations of the form~\eqref{eq:exact} trace back to Delves and Lyness~\cite{DelvesLyness1967} and Burniston and Siewert~\cite{BurnistonSiewert1973}; more recently, Ullisch~\cite{Ullisch2020} solved the geometric goat problem via an analogous quotient. The new element is an explicit circle that isolates the median for all values of the parameters. Via~\eqref{eq:schadner}, formula~\eqref{eq:exact-ig} also yields the implied volatility at relative price $\bar c=\frac12$ for every strike $K\ne F$, namely $v^2=4z$ with $u=\frac{|k|}2$.

\begin{remark}\label{rem:circle-intuition}
The representation~\eqref{eq:exact} rests on a residue variant of the argument principle (Appendix~\ref{app:cauchy}). Whenever an analytic function $H$ has a single simple zero $m$ inside a closed disk $\overline\Delta$ with boundary circle $\mathcal C$, the classical argument principle recovers $m$ as $\frac{1}{2\pi i}\oint_{\mathcal C} x\,\frac{H'(x)}{H(x)}\dd x$, which requires evaluating $H'$ along the contour. Instead, applying Cauchy's integral formula directly to $1/H(x)=\mathcal K(x)/(x-m)$ yields $\oint_{\mathcal C} (x/H(x))\dd x=2\pi i\,m/H'(m)$ and $\oint_{\mathcal C} (1/H(x))\dd x=2\pi i/H'(m)$; taking their ratio cancels the unknown slope $H'(m)=f(m)$ and evaluates only $F_X-\frac12$ on $\mathcal C$. Confining the integration to a bounded circle inside the right half-plane avoids the unbounded Bromwich-type contours of Schadner~\cite{Schadner2026b} (eliminating contour truncation) and ensures that the periodic integrand on $[0,\pi]$ is smooth and real-analytic, so the trapezoidal rule converges geometrically.
\end{remark}

The main analytical task in proving Theorem~\ref{thm:exact} is certifying that the disk bounded by $\mathcal C$ contains $m$ and no other zero of $F_X-\frac12$ uniformly in $(p,a,b)$. We establish this in two steps: enclosing $m$ between two explicit points (Section~\ref{subsec:loc}), and showing that $\operatorname{Re}f>0$ throughout the disk (Section~\ref{subsec:disc}).

\subsection{Notation}

Throughout this section, $p>0$, $a>0$, and $b\ge0$, and we set $A=\frac a2$, $B=\frac b2$, and
\[
\varphi(x)\triangleq Ax-\frac Bx .
\]
The function $\varphi$ is strictly increasing on $\oointerval{0}{\infty}$, and $\varphi(\psi(q))=q$ whenever $\psi(q)>0$. When $b=0$, we have $\psi(q)=\max(q,0)/A$.

\subsection{Location of the median}\label{subsec:loc}

We first enclose the median $m$ between two values of $\psi$. This enclosure shows that $m$ lies inside the disk of Theorem~\ref{thm:exact}, and it is the starting interval of the bounds of Section~\ref{sec:bounds}. The next proposition extends the classical gamma-median inequality $p-\frac13<m<p$ of Chen and Rubin~\cite{ChenRubin1986} (recovered at $b=0$, $a=2$) to the entire generalized inverse Gaussian family.

\begin{proposition}\label{prop:loc}
For $p>0$, $a>0$, and $b\ge0$, the median $m$ of $\GIG(p,a,b)$ satisfies, with $\psi(q)=\frac1a\big(q+\sqrt{q^2+ab}\big)$,
\[
\psi\big(\max(0,p-\tfrac13)\big)<m<\psi(p) .
\]
\end{proposition}

\begin{proof}
Let $q\ge0$ with $\psi(q)>0$, and put $R=\sqrt{q^2+ab}$. Setting $x=\psi(q)e^y$ gives $Ax+B/x=R\cosh y+q\sinh y$, so the density of $\log(X/\psi(q))$ is proportional to $e^{py-q\sinh y-R\cosh y}$, and
\[
\PP(X>\psi(q))-\PP(X<\psi(q))=C\int_0^\infty e^{-R\cosh y}\sinh(py-q\sinh y)\dd y,\qquad C>0 .
\]
For $q=p$ the integrand is strictly negative, so $m<\psi(p)$. For $q=0$ and $b>0$ it is strictly positive, so $m>\psi(0)$; for $b=0$, $\psi(0)=0<m$.

It remains to show that $m>\psi(p-\frac13)$ when $p>\frac13$. The variable $\Xi=X^{1/3}$ has density proportional to $e^{h(s)}$, where
\[
h(s)=(3p-1)\log s-As^3-Bs^{-3},\qquad
h'(s)=\frac{3p-1}s-3As^2+3Bs^{-4} .
\]
Put $s_0=\psi(p-\frac13)^{1/3}$, so that $\varphi(s_0^3)=p-\frac13$, i.e., $3p-1=3As_0^3-3Bs_0^{-3}$. For $0<t<s_0$, this yields
\[
h'(s_0+t)+h'(s_0-t)=\frac{6A\,t^4}{s_0^2-t^2}+3B\Big(\frac1{(s_0+t)^4}+\frac1{(s_0-t)^4}-\frac2{s_0^2(s_0^2-t^2)}\Big)>0,
\]
since the sum of the first two fractions in parentheses is at least $2(s_0^2-t^2)^{-2}$. Hence $h(s_0+t)>h(s_0-t)$ for all $0<t<s_0$, proving $\PP(\Xi>s_0)>\PP(\Xi<s_0)$.
\end{proof}

\subsection{The density on the disk}\label{subsec:disc}

Set $x_0=\psi(p-1)$ and $x_1=\psi(p+\frac12)$, and let $\Delta$ be the open disk with diameter $(x_0,x_1)$. By Proposition~\ref{prop:loc}, $m\in\Delta$. The density~\eqref{eq:density} extends analytically to the right half-plane $\operatorname{Re}x>0$.

\begin{lemma}\label{lem:arg}
We have $|\arg f(x)|<\frac\pi2$ for all $x\in\Delta$.
\end{lemma}

\begin{proof}
Write $x=|x|e^{i\chi}$ and $Q=\varphi(|x|)$. By symmetry we may assume $0\le\chi<\frac\pi2$. Then
\begin{equation}\label{eq:arg}
\arg f(x)=(p-1)\chi-Q\sin\chi .
\end{equation}
Since $x_0<|x|<x_1$, we have $p-1<Q<p+\frac12$.

\emph{Case $p\ge1$.} Write $\arg f(x)=(p-1)(\chi-\sin\chi)-(Q-p+1)\sin\chi$. The second term lies in $[-\frac32,0]$. For the first, $\chi-\sin\chi\le(\frac\pi2-1)\sin\chi$, and $\sin\chi\le(x_1-x_0)/(x_1+x_0)$ on $\Delta$. From $\varphi(x_1)-\varphi(x_0)=\frac32$ we obtain $x_1-x_0\le\frac3{2A}$, while $Ax_0\ge\varphi(x_0)=p-1$. Thus $(p-1)\sin\chi\le\frac34$, giving $-\frac32\le\arg f(x)\le\frac34(\frac\pi2-1)<\frac\pi2$.

\emph{Case $p<1$.} Since $Q>p-1$, $-\arg f(x)=(1-p)\chi+Q\sin\chi\ge(1-p)(\chi-\sin\chi)\ge0$. If $Q\le0$, then $-\arg f(x)\le(1-p)\chi<\frac\pi2$. Suppose $Q>0$. Because $x\in\Delta$, $|x|^2-(x_0+x_1)|x|\cos\chi+x_0x_1<0$, whence
\[
\cos\chi>\frac{|x|^2+x_0x_1}{|x|(x_0+x_1)}\ge\frac{|x|}{x_1}\ge\frac Q{p+\frac12} .
\]
The second inequality holds because $|x|\le x_1$, and the third because $\varphi(x)/x$ is increasing. Therefore $-\arg f(x)<(1-p)\chi+\frac{2p+1}4\sin2\chi$. If $p>\frac14$, this is at most $(1-p)\frac\pi2+\frac{2p+1}4<\frac\pi2$. If $p\le\frac14$, using $\sin2\chi\le\pi-2\chi$ bounds it by $(1-p)\chi+(p+\frac12)(\frac\pi2-\chi)\le(1-p)\frac\pi2$, since $p+\frac12\le1-p$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:exact}}\label{subsec:proof-exact}

Because Lemma~\ref{lem:arg} guarantees that $\operatorname{Re}F_X'=\operatorname{Re}f>0$ throughout the convex disk $\Delta$, integrating along radial segments from $m$ rules out any second zero of $F_X-\frac12$ in $\overline\Delta$. The next elementary lemma formalizes this uniqueness step.

\begin{lemma}\label{lem:disc}
Let $\Delta$ be an open disk centered on the real axis, and let $H$ be analytic in $\Delta$ and continuous on $\overline\Delta$, with $\operatorname{Re}H'>0$ in $\Delta$ and $H(m)=0$ for some $m\in\Delta$. Then $m$ is the unique zero of $H$ in $\overline\Delta$, and $\mathcal K(x)=(x-m)/H(x)$ (with $\mathcal K(m)=1/H'(m)$) is analytic in $\Delta$ and continuous on $\overline\Delta$, with positive real part.
\end{lemma}

\begin{proof}
For every $x\in\overline\Delta\setminus\{m\}$, the segment from $m$ to $x$ lies in $\Delta$ except possibly at $x$, so
\[
\frac{H(x)}{x-m}=\int_0^1H'\big(m+s(x-m)\big)\dd s
\]
has positive real part (for $x$ on the circle, the integral is a limit as the upper endpoint tends to $1$, and the real part of the integrand is positive on $[0,1[$). In particular, it is nonzero, and its reciprocal $\mathcal K(x)$ also has positive real part.
\end{proof}

By Lemma~\ref{lem:arg}, Lemma~\ref{lem:disc} applies to $H=F_X-\frac12$ on the disk $\Delta$ of Section~\ref{subsec:disc}, whose boundary is $\mathcal C$. (When $b=0$ and $p\le1$, $0\in\mathcal C$ and $H$ remains continuous at $0$.) Since $1/H(x)=\mathcal K(x)/(x-m)$, Cauchy's integral formula gives
\[
\oint_{\mathcal C}\frac{x\dd x}{H(x)}=2\pi i\,m\,\mathcal K(m),\qquad \oint_{\mathcal C}\frac{\mathrm dx}{H(x)}=2\pi i\,\mathcal K(m),
\]
whose quotient is $m$. Setting $x=x_{\mathcal C}+\varrho e^{i\vartheta}$ and using $H(\bar x)=\overline{H(x)}$ yields the second form of~\eqref{eq:exact}. \qed

\subsection{The inverse Gaussian distribution}\label{subsec:ig}

Let $X\sim\IG(\mu,\lambda)$, $u=\lambda/\mu$, and $Z=\lambda/X$. Then $Z\sim\GIG(\frac12,1,u^2)$, and by Shuster~\cite{Shuster1968},
\begin{equation}\label{eq:cdfZ}
\PP(Z\le z)=\Phi\Big(\frac{z-u}{\sqrt z}\Big)-e^{2u}\,\Phi\Big(-\frac{z+u}{\sqrt z}\Big)=G_u(z)+\frac12 .
\end{equation}
Hence the median of $X$ is $m=\lambda/z_*$, where $z_*$ is the real zero of $G_u$. By~\eqref{eq:ig-bounds} (proved independently in Section~\ref{sec:bounds}), we have $u<z_*<u+1$.

The derivative $G_u'$ is the density of $Z$, given by~\eqref{eq:density} with $p=\frac12$, $a=1$, and $b=u^2$. In the disk $\Delta'$ with diameter $(u,u+1)$ we have $u<|z|<u+1$, so $0<\varphi(|z|)<\varphi(u+1)=\frac{2u+1}{2(u+1)}$ and $\sin\chi\le\frac1{2u+1}$ for $\chi=|\arg z|$. By~\eqref{eq:arg},
\[
|\arg G_u'(z)|\le\frac\chi2+\varphi(|z|)\sin\chi\le\frac\pi4+\frac1{2(u+1)}<\frac\pi2 ,\qquad z\in\Delta' .
\]
Lemma~\ref{lem:disc} therefore applies to $G_u$ on $\Delta'$, and~\eqref{eq:exact-ig} follows exactly as~\eqref{eq:exact}.

\subsection{Quantiles of other orders and implied volatility}\label{subsec:orders}

The circles of Theorem~\ref{thm:exact} and of~\eqref{eq:exact-ig} do not depend on the level $\frac12$. The same formulas therefore give every quantile that lies inside them.

\begin{corollary}\label{cor:orders}
\begin{enumerate}
\item[\textup{(i)}] Let $p>0$, $a>0$, $b\ge0$, and $F_X(\psi(p-1))<\alpha<F_X(\psi(p+\frac12))$. Then the quantile of order $\alpha$ of $\GIG(p,a,b)$ is given by~\eqref{eq:exact} with $F_X-\frac12$ replaced by $F_X-\alpha$ and with the same circle.
\item[\textup{(ii)}] Let $K\ne F$, $u=\frac{|k|}2$, and
\begin{equation}\label{eq:price-range}
\tfrac12-e^{2u}\,\Phi(-2\sqrt u)<\bar c<\Phi\Big(\frac1{\sqrt{u+1}}\Big)-e^{2u}\,\Phi\Big(-\frac{2u+1}{\sqrt{u+1}}\Big).
\end{equation}
Then the total implied volatility is $v=2\sqrt z$, where $z$ is given by~\eqref{eq:exact-ig} with $G_u$ replaced by $G_u+\frac12-\bar c$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) The hypothesis states that the quantile $x_\alpha$ belongs to $\Delta$. The derivative of $F_X-\alpha$ is $f$, so Lemmas~\ref{lem:arg} and~\ref{lem:disc} apply to $H=F_X-\alpha$ with zero $x_\alpha$, and the proof of Theorem~\ref{thm:exact} is unchanged. (ii) By~\eqref{eq:schadner}, with $Z=u/Y$ and $Y\sim\IG(1,u)$, we have $\bar c=\PP(Z\le\frac{v^2}4)$. By~\eqref{eq:cdfZ}, the function $z\mapsto G_u(z)+\frac12$ is the distribution function of $Z$, and~\eqref{eq:price-range} states that $\frac{v^2}4$ lies in $\oointerval{u}{u+1}$. The bound on $|\arg G_u'|$ in $\Delta'$ and Lemma~\ref{lem:disc} give the formula.
\end{proof}

As $k\to0$, the interval~\eqref{eq:price-range} tends to $\oointerval{0}{\Phi(1)-\Phi(-1)}$, where $\Phi(1)-\Phi(-1)=0.682\dots$ As $|k|\to\infty$, both endpoints tend to $\frac12$.

\section{Explicit bounds for the median}\label{sec:bounds}

We now construct explicit two-sided bounds that enclose the median to arbitrary accuracy. Indexed by an integer $n\ge0$, the brackets shrink rapidly as $n$ grows at the cost of a small number of additional evaluations.

\subsection{Chord and tangent}\label{subsec:chord}

Let $G$ be a strictly increasing function with derivative $g>0$, and let $x_0^-<x_0^+$ satisfy $G(x_0^-)<0<G(x_0^+)$. In our applications $G=F_X-\frac12$ for a distribution function $F_X$, so its zero is the median, and $x_0^-,x_0^+$ are initial lower and upper bounds known in advance. Each iteration tightens the bracket: for $n\ge1$, define
\begin{equation}\label{eq:steps}
x_n^+\triangleq\frac{x_{n-1}^-\,G(x_{n-1}^+)-x_{n-1}^+\,G(x_{n-1}^-)}{G(x_{n-1}^+)-G(x_{n-1}^-)},\qquad
x_n^-\triangleq\max\Big(x_{n-1}^-,\;x_n^+-\frac{G(x_n^+)}{g(x_n^+)}\Big) .
\end{equation}
Here $x_n^+$ is the root of the secant chord of $G$ between $x_{n-1}^-$ and $x_{n-1}^+$, and the second argument is the root of the tangent line at $x_n^+$. Whenever $G$ is concave, they bracket the zero of $G$ (Figure~\ref{fig:error}, left). Each step requires two new evaluations of $G$ and one evaluation of $g$.

\begin{figure}[!htb]
\centering
\includegraphics[width=.95\textwidth]{figures/fig_bounds.pdf}
\caption{Left: one step of~\eqref{eq:steps}. The chord and tangent bracket the zero $m$ of a concave function, illustrated here for the gamma distribution with shape $1$ ($G(x)=\frac12-e^{-x}$, $m=\log2$). The initial bounds $x_0^-$ and $x_0^+$ are drawn wider than the values $\frac23$ and $1$ from Theorem~\ref{thm:gig-bounds} for visual clarity. Right: relative gap between the lower and upper bounds for the median of $\IG(\mu,\lambda)$ after $n$ steps.}
\label{fig:error}
\end{figure}

\subsection{The two theorems}\label{subsec:thm-bounds}

We start with the inverse Gaussian distribution, where $G$ involves only $\Phi$ and elementary functions and the initial bracket consists of rational functions of $\mu$ and $\lambda$. For $\beta>0$ and $u>0$, put
\begin{equation}\label{eq:rho}
\rho_\beta(u)\triangleq\frac12-\frac{\frac12-\kappa}{1+\beta u},\qquad \kappa\triangleq\Phi^{-1}(\tfrac34)^2=0.4549\dots
\end{equation}
Two specific constants $\beta$ enter:
\begin{equation}\label{eq:constants}
\beta_-\triangleq24\big(\tfrac12-\kappa\big)=1.0815\dots,\qquad
\beta_+\triangleq\frac{1}{\frac12-\kappa}\Big(\frac{\sqrt\kappa}{2\,\Phi'(\sqrt\kappa)}-1\Big)=1.3595\dots
\end{equation}

\begin{mainresult}
\begin{theorem}[Bounds for the inverse Gaussian distribution]\label{thm:ig-bounds}
Let $m$ be the median of the inverse Gaussian distribution $\IG(\mu,\lambda)$ with mean $\mu$ and shape $\lambda$, and put $u=\lambda/\mu$. Set
\[
\rho_-=\frac12-\frac{\frac12-\kappa}{1+\beta_-u},\qquad \rho_+=\frac12-\frac{\frac12-\kappa}{1+\beta_+u},
\]
with the constants $\kappa=0.4549\dots$, $\beta_-=1.0815\dots$, and $\beta_+=1.3595\dots$ from~\eqref{eq:rho} and~\eqref{eq:constants}. Starting from $z_0^-=u+\rho_-$ and $z_0^+=u+\rho_+$, let $z_n^-$ and $z_n^+$ be produced by $n$ steps~\eqref{eq:steps} of the chord-and-tangent method applied to
\[
G_u(z)=\Phi\Big(\frac{z-u}{\sqrt z}\Big)-e^{2u}\,\Phi\Big(-\frac{z+u}{\sqrt z}\Big)-\frac12 .
\]
For all $\mu,\lambda>0$ and all $n\ge0$,
\begin{equation}\label{eq:tight}
\frac\lambda{z_n^+}\le m\le\frac\lambda{z_n^-}\qquad\text{and}\qquad \frac{z_n^+}{z_n^-}-1<10^{-2\cdot3^n} .
\end{equation}
In particular, for $n=0$,
\begin{equation}\label{eq:ig-bounds}
\frac1\mu+\frac{\rho_-}\lambda<\frac1m<\frac1\mu+\frac{\rho_+}\lambda ,
\end{equation}
and the ratio of these two bounds is less than $1.003$. The constants are optimal: the first inequality fails for some $u$ if $\beta_-$ is replaced by any larger number, and the second if $\beta_+$ is replaced by any smaller number.
\end{theorem}
\end{mainresult}

Thus the relative bracket width is below $10^{-2}$, $10^{-6}$, $10^{-18}$, and $10^{-54}$ for $n=0,1,2,3$, tripling the number of exact digits at each step. Since $\kappa<\rho_\beta<\frac12$, \eqref{eq:ig-bounds} implies the simpler bounds $\frac1\mu+\frac\kappa\lambda<\frac1m<\frac1\mu+\frac1{2\lambda}$, whose ratio can reach $1.099$. Via~\eqref{eq:schadner}, Theorem~\ref{thm:ig-bounds} also brackets implied volatility at relative price $\bar c=\frac12$ for every strike $K\ne F$: $v^2$ lies between $4z_n^-$ and $4z_n^+$ with $u=\frac{|k|}2$. At this price, these bounds complement Theorem~\ref{thm:iv-bounds} by guaranteeing uniform accuracy across all strikes after $n$ steps.

The same method extends to the entire $\GIG$ family, starting from the bracket $\big(\psi(p-\frac13),\psi(p)\big)$ containing the median (Proposition~\ref{prop:loc}), which reduces for the gamma distribution to the theorem of Chen and Rubin~\cite{ChenRubin1986}.

\begin{mainresult}
\begin{theorem}[Bounds for the whole family]\label{thm:gig-bounds}
Let $m$ be the median of $\GIG(p,a,b)$ with $p>\frac13$, $a>0$, and $b\ge0$; the case $b=0$ is the gamma distribution. Let $f$ be its density~\eqref{eq:density} and $F_X$ its distribution function. Starting from
\[
x_0^-=\psi(p-\tfrac13),\qquad x_0^+=\psi(p),\qquad\text{where}\quad \psi(q)=\frac{q+\sqrt{q^2+ab}}a,
\]
let $x_n^-$ and $x_n^+$ be produced by $n$ steps~\eqref{eq:steps} of the chord-and-tangent method for $G=F_X-\frac12$, with derivative $g=f$. Then $x_n^-\le m\le x_n^+$ for all $n\ge0$. If $p\ge1$, then for all $n\ge1$,
\begin{equation}\label{eq:gig-errors}
0\le\frac{x_n^+}m-1\le\varepsilon^{3^{n-1}},\qquad
0\le1-\frac{x_n^-}m\le\varepsilon^{2\cdot3^{n-1}},\qquad
\varepsilon=\frac{3p}{8\,(3p-1)^3}\le\frac3{64} .
\end{equation}
\end{theorem}
\end{mainresult}

For fixed $p$ and $n$, these bounds are explicit functions of $a$ and $b$ (see the end of Section~\ref{subsec:proof-gig}); for $p<0$, one passes to $1/X\sim\GIG(-p,b,a)$.

\begin{remark}\label{rem:bounds-geometry}
Two complementary mechanisms underlie Theorems~\ref{thm:ig-bounds} and~\ref{thm:gig-bounds}. First, the interval $[\psi(p-\frac13),\psi(p)]$ lies strictly to the right of the mode $\psi(p-1)$ whenever $p>\frac13$. On this interval the density $f$ is strictly decreasing, so $G=F_X-\frac12$ is strictly concave. Every secant chord therefore lies below the graph of $G$ (yielding a certified upper bound $x_n^+$), while every tangent line lies above it (yielding a certified lower bound $x_n^-$; Figure~\ref{fig:error}, left). Pairing a chord step (whose error scales as the product $\tau\varepsilon$ of the two endpoint errors) with a tangent step at $x_n^+$ (which squares the updated upper error) compounds the two orders into cubic convergence per iteration. Second, the rational $n=0$ inverse Gaussian bounds~\eqref{eq:ig-bounds} arise by matching the two exact asymptotic regimes of the shift $r(u)=\lambda/m-u$ as $u=\lambda/\mu$ varies: as $u\to0$, $r(u)=\kappa+\beta_+(\frac12-\kappa)u+O(u^2)$ with $\kappa=\Phi^{-1}(\frac34)^2$, whereas as $u\to\infty$, $r(u)=\frac12-\frac{1}{24u}+O(u^{-2})$. Interpolating these two limits with the minimal rational form $\rho_\beta(u)=\frac12-\frac{\frac12-\kappa}{1+\beta u}$ fixes $\beta_+$ from the slope at $0$ and $\beta_-$ from the leading $1/u$ coefficient at $\infty$, giving globally valid rational bounds that are asymptotically sharp at both ends and remain within $0.3\,\%$ across all $u>0$.
\end{remark}

\subsection{Proof for the whole family}\label{subsec:proof-gig}

We prove Theorem~\ref{thm:gig-bounds}. Let $p>\frac13$. By~\eqref{eq:density},
\begin{equation}\label{eq:logder}
\frac{f'(x)}{f(x)}=\frac{p-1-\varphi(x)}x .
\end{equation}
For $\psi(p-\frac13)\le x\le \psi(p)$ we have $p-\frac13\le\varphi(x)\le p$, so
\begin{equation}\label{eq:logder-bound}
-\frac1x\le\frac{f'(x)}{f(x)}\le-\frac2{3x} .
\end{equation}
Hence $f$ is decreasing, and $G=F_X-\frac12$ is strictly increasing and strictly concave on this interval. Integrating~\eqref{eq:logder-bound} also yields $f(x)/f(y)\le y/x$ for $x<y$ in this interval.

\begin{lemma}\label{lem:step}
Let $\psi(p-\frac13)\le x_1\le m\le x_2\le \psi(p)$ with $x_1<x_2$, let $x^+$ be the zero of the chord of $G$ between $x_1$ and $x_2$, and let $x^-$ be the zero of the tangent of $G$ at $x^+$. Then $x^-\le m\le x^+\le x_2$. Writing $x_1=(1-\tau)m$, $x_2=(1+\varepsilon)m$, $\delta=\frac{x_2}{x_1}-1$, and $x^+=(1+\varepsilon')m$, we have
\[
\varepsilon'\le\frac{(1+\delta)^2}2\,\tau\,\varepsilon,\qquad \varepsilon'\le\frac{(1+\delta)\,\delta^2}8,\qquad
0\le1-\frac{x^-}m\le\frac{(1+\varepsilon')\,\varepsilon'^2}2 .
\]
\end{lemma}

\begin{proof}
Because $G$ is concave, the chord lies below the graph and thus vanishes after $G$, giving $m\le x^+\le x_2$; the tangent at $x^+$ lies above the graph on $[m,x^+]$ and thus vanishes before $G$, giving $x^-\le m$.

At $x=m$, the vertical distance between the graph and the chord equals $\frac12|f'(s)|(m-x_1)(x_2-m)$ for some $s\in\oointerval{x_1}{x_2}$, while the slope of the chord is at least $f(x_2)$. By~\eqref{eq:logder-bound}, $|f'(s)|\le f(s)/s\le f(x_1)/x_1$ and $f(x_1)/f(x_2)\le1+\delta$. Therefore
\[
x^+-m\le\frac{1+\delta}{2x_1}\,(m-x_1)(x_2-m) .
\]
The first inequality follows because $\frac m{x_1}\le1+\delta$, and the second because $(m-x_1)(x_2-m)\le\frac14(x_2-x_1)^2=\frac14\delta^2x_1^2$ with $x_1\le m$. Finally, by Taylor's formula at $x^+$, $m-x^-=\frac{|f'(s)|}{2f(x^+)}(x^+-m)^2$ for some $s\in\oointerval{m}{x^+}$, where $|f'(s)|\le f(m)/m$ and $f(m)/f(x^+)\le1+\varepsilon'$.
\end{proof}

By Proposition~\ref{prop:loc}, Lemma~\ref{lem:step} applies to the initial interval, and by induction to all subsequent intervals $(x_n^-,x_n^+)$ (if $x_n^-=x_n^+$, the construction terminates with $m=x_n^\pm$). This proves $x_n^-\le m\le x_n^+$. Now let $p\ge1$, and write $x_n^+=(1+\varepsilon_n)m$ and $x_n^-=(1-\tau_n)m$. Since $\psi(q)/q$ is decreasing for $q>0$, the initial interval satisfies $\delta\le\frac p{p-1/3}-1=\frac1{3p-1}$, and the second inequality of Lemma~\ref{lem:step} gives $\varepsilon_1\le\varepsilon$. The third inequality yields $\tau_n\le\frac12(1+\varepsilon_n)\varepsilon_n^2\le\varepsilon_n^2$. Since $\varepsilon_n\le\varepsilon_1\le\frac3{64}$ and $\tau_n\le\tau_1$, we have $1+\delta\le\frac{1+\varepsilon_1}{1-\tau_1}<1.05$ for all subsequent intervals, so the first inequality gives
\begin{equation}\label{eq:cubic}
\varepsilon_{n+1}\le\frac{(1+\delta)^2}2\,\tau_n\,\varepsilon_n\le\frac{(1+\delta)^2(1+\varepsilon_n)}4\,\varepsilon_n^3<\frac13\,\varepsilon_n^3,\qquad n\ge1 .
\end{equation}
This establishes~\eqref{eq:gig-errors} by induction.

\emph{Explicitness of the bounds.} Fix $p$ and set $a=b=\omega$ by~\eqref{eq:scale}. The initial endpoints $x_0^\pm$ are algebraic in $\omega$. Given an explicit function $x_j(\omega)$, we verify that $F_X(x_j)$ is explicit. Let $\mathcal E(x,\omega)=\int_0^xf\dd s$ (without the factor $1/Z$) and $\widetilde g(\omega)=\mathcal E(x_j(\omega),\omega)$. Differentiating $i$ times shows that $\partial_\omega^i\mathcal E$ evaluated at $x=x_j(\omega)$ equals $D^i\widetilde g$ plus an explicit function, because $\partial_x\mathcal E=f$ is explicit. By the linear differential equation for $\mathcal E$ established in~\cite{Portier2026nonexistence}, $\sum_ia_i\,\partial_\omega^i\mathcal E=Rf$ (with no boundary term at $0$), so $\widetilde g$ satisfies a linear differential equation with explicit coefficients and explicit right-hand side. The normalizing integral over $\oointerval{0}{\infty}$ is $2K_p(\omega)$, which is also explicit. Since the maximum of two explicit functions agrees with one of them on some interval, every iterate $x_n^\pm$ is explicit. \qed

\subsection{Proof for the inverse Gaussian distribution: rational bounds}\label{subsec:proof-ig}

We prove~\eqref{eq:ig-bounds} and the accompanying statements in Theorem~\ref{thm:ig-bounds}. Let $z_*$ be the zero of $G_u$, so that $\frac1m=\frac{z_*}\lambda$, and set $r(u)=z_*-u$. The claim is $\rho_-<r<\rho_+$. As in Section~\ref{sec:ivproof}, $\phi=\Phi'$ is the standard normal density and $M(t)=\Phi(-t)/\phi(t)$ is the Mills ratio, satisfying $M'(t)=tM(t)-1$.

\emph{The auxiliary function.} Fix $\beta>0$, write $\rho=\rho_\beta$, and put
\[
z=u+\rho(u),\qquad y=2\sqrt z,\qquad s=\frac{z-u}{\sqrt z}=\frac\rho{\sqrt z},\qquad t=\frac{z+u}{\sqrt z}=\frac{2u+\rho}{\sqrt z}.
\]
Then $s+t=y$ and $t^2-s^2=4u$, so $e^{2u}\phi(t)=\phi(s)$. By~\eqref{eq:cdfZ},
\[
\Delta(u)\triangleq-G_u(z)=\Phi(-s)+\phi(s)M(t)-\tfrac12 ,
\]
and $\Delta(u)>0$ if and only if $z<z_*$, i.e., $\rho<r$. A prime denotes differentiation with respect to $u$. Since $tt'-ss'=2$,
\begin{equation}\label{eq:Delta}
\Delta'=\phi(s)\big(2M(t)-s'-t'\big)=2\phi(s)\,\Psi,\qquad \Psi=M(t)-\tfrac12y' .
\end{equation}
From $M(t)'=(tM(t)-1)\,t'$ and $M(t)=\Psi+\frac12y'$ we obtain $\Psi'=tt'\,\Psi+W$, or equivalently
\begin{equation}\label{eq:W}
\big(e^{-t^2/2}\Psi\big)'=e^{-t^2/2}W,\qquad W=\big(\tfrac12ty'-1\big)t'-\tfrac12y'' .
\end{equation}
The function $W$ is algebraic. From $t'=(2+sy')/y$, $yy'=2(1+\rho')$, and $yy''+y'^2=2\rho''$,
\[
2z^2\,yW=z(1+\rho')^2-\big(2z-(2u+\rho)(1+\rho')\big)\big(2z+\rho(1+\rho')\big)-2z^2\rho'' .
\]
Multiplying the right-hand side by $(1+\beta u)^6$ yields a polynomial $P_\beta(u)$ of degree at most $6$, whose leading coefficient $\frac14\beta^5(\beta_--\beta)$ vanishes at $\beta=\beta_-$. Expanding, with coefficients rounded to three significant digits,
\begin{align*}
P_-(u)&=0.184\,u^5+0.550\,u^4+0.505\,u^3+0.0378\,u^2-0.157\,u-0.0562,\\
P_+(u)&=-0.323\,u^6-0.452\,u^5+0.328\,u^4+0.862\,u^3+0.462\,u^2+0.0485\,u-0.0134.
\end{align*}
By Descartes' rule of signs, $P_-$ has a unique positive root and sign pattern $(-,+)$ on $\oointerval{0}{\infty}$, while $P_+$ has at most two positive roots and satisfies $P_+(1)>0$, giving sign pattern $(-,+,-)$ on $\oointerval{0}{\infty}$.

\emph{Boundary values.} As $u\to0^+$, both $s$ and $t$ tend to $\sqrt\kappa$, and $M(\sqrt\kappa)=\frac1{4\phi(\sqrt\kappa)}$. Thus $\Delta(0)=\frac14+\frac14-\frac12=0$ and
\begin{equation}\label{eq:Psi0}
\Psi(0)=M(\sqrt\kappa)-\frac{1+\rho'(0)}{2\sqrt\kappa}=\frac{\frac12-\kappa}{2\sqrt\kappa}\,(\beta_+-\beta).
\end{equation}
As $u\to\infty$, $s\to0$, $t\to\infty$, and $y'\to0$, so $\Delta\to0$ and $e^{-t^2/2}\Psi\to0$.

\emph{First inequality ($\beta=\beta_-$).} By~\eqref{eq:Psi0}, $\Psi(0)>0$. By~\eqref{eq:W}, $e^{-t^2/2}\Psi$ decreases and then increases to its limit $0$; hence it is negative on the second interval and changes sign exactly once, from $+$ to $-$. By~\eqref{eq:Delta}, $\Delta$ increases from $0$ and then decreases to $0$, so $\Delta>0$ (i.e., $\rho_-<r$) on $\oointerval{0}{\infty}$.

\emph{Second inequality ($\beta=\beta_+$).} Here $\Psi(0)=0$. The function $e^{-t^2/2}\Psi$ decreases from $0$, increases, and then decreases to its limit $0$; thus it is negative on the first interval, positive on the third, and changes sign exactly once, from $-$ to $+$. Hence $\Delta$ decreases from $0$ and then increases to $0$, giving $\Delta<0$ (i.e., $r<\rho_+$) on $\oointerval{0}{\infty}$.

\emph{Ratio of the bounds.} Let $\bar\kappa=\frac12-\kappa$. The ratio minus $1$ satisfies
\begin{equation}\label{eq:ratio}
\begin{aligned}
\frac{\rho_+(u)-\rho_-(u)}{u+\rho_-(u)}&<\frac{\bar\kappa\,(\beta_+-\beta_-)\,u}{(1+\beta_-u)(1+\beta_+u)(u+\kappa)}\\
&<\frac{\bar\kappa\,(\beta_+-\beta_-)}{1+\kappa(\beta_-+\beta_+)+2\sqrt{\kappa(\beta_-+\beta_++\kappa\,\beta_-\beta_+)}}<0.0028 .
\end{aligned}
\end{equation}
For the second inequality, expand the denominator, divide by $u$, drop the positive term $\beta_-\beta_+u^2$, and apply $\frac\kappa u+Bu\ge2\sqrt{\kappa B}$.

\emph{Optimality.} For $\rho=r$ we have $\Delta\equiv0$, hence $\Psi\equiv0$ and $r'(u)=2\sqrt{z_*}\,M(t)-1$. As $u\to0^+$, $r\to\kappa$ by~\eqref{eq:ig-bounds} and $r'(u)\to2\sqrt\kappa\,M(\sqrt\kappa)-1=\beta_+\,\bar\kappa$, while $\rho_\beta(0)=\kappa$ and $\rho_\beta'(0)=\beta\,\bar\kappa$; thus $r<\rho_\beta$ near $0$ requires $\beta\ge\beta_+$. As $u\to\infty$, $s\to0$ and $t\to\infty$. The identity $\Delta=0$ reads $\big(\frac12-\Phi(-s)\big)/\phi(s)=M(t)$, where the left-hand side is $s+\frac{s^3}3+O(s^5)$ and $M(t)=\frac1t-\frac1{t^3}+O(t^{-5})$. Hence $s=\frac1t-\frac4{3t^3}+O(t^{-5})$, and
\[
r=s\sqrt{z_*}=\frac{s(s+t)}2=\frac12-\frac1{6t^2}+O(t^{-4})=\frac12-\frac1{24u}+O(u^{-2}),
\]
whereas $\rho_\beta=\frac12-\frac{\bar\kappa}{\beta u}+O(u^{-2})$. Consequently, $\rho_\beta<r$ for large $u$ requires $\beta\le24\bar\kappa=\beta_-$. \qed

\subsection{Proof for the inverse Gaussian distribution: chord and tangent}\label{subsec:proof-tight}

We prove~\eqref{eq:tight}. For $n=0$, this follows from~\eqref{eq:ig-bounds} and~\eqref{eq:ratio}. The derivative $G_u'$ is the density of $\GIG(\frac12,1,u^2)$, for which $\varphi(z)=\frac12\big(z-\frac{u^2}z\big)$. Whenever $z=u+\rho$ with $\kappa\le\rho\le\frac12$, we have
\[
\varphi(z)=\frac{\rho\,(2u+\rho)}{2(u+\rho)}\in\Big[\frac\kappa2,\frac12\Big],\qquad \frac12-\frac13=\frac16<\frac\kappa2 .
\]
Hence $\psi(\frac16)<z_0^-<z_*<z_0^+<\psi(\frac12)$, so Lemma~\ref{lem:step} applies with $p=\frac12$, $a=1$, and $b=u^2$ to every interval $(z_n^-,z_n^+)$. This yields $z_n^-\le z_*\le z_n^+$, proving the first part of~\eqref{eq:tight}. Put $z_n^+=(1+\varepsilon_n)z_*$ and $z_n^-=(1-\tau_n)z_*$. For the initial interval, $\delta<0.0028$ by~\eqref{eq:ratio}, giving $\varepsilon_1<0.99\cdot10^{-6}$. As above, $\tau_n\le\varepsilon_n^2$ and $\varepsilon_{n+1}<\frac13\varepsilon_n^3$, whence $\varepsilon_n<0.99\cdot10^{-2\cdot3^n}$ for all $n\ge1$, and
\[
\frac{z_n^+}{z_n^-}-1=\frac{\varepsilon_n+\tau_n}{1-\tau_n}<10^{-2\cdot3^n} . \qed
\]

\section{Comparison with earlier bounds}\label{sec:illus}

The numerical values in this section were computed to high precision; they are not used in any proof. We define the \emph{gap} between a lower and an upper bound as their ratio minus $1$, reported in percent.

\subsection{The implied volatility}\label{subsec:illus-iv}

\begin{figure}[!htb]
\centering
\includegraphics[width=.97\textwidth]{figures/fig_iv.pdf}
\caption{Gap between the lower and upper bounds for implied volatility (logarithmic scale; lower curves indicate tighter bounds). Blue: Theorem~\ref{thm:iv-bounds} after $n$ price evaluations. Orange: the best fixed bounds of Tehranchi~\cite{Tehranchi2016} (dotted) and Choi, Huh, and Su~\cite{ChoiHuhSu2024} (solid), independent of $n$. Left: as a function of the price for strike $K/F=1.2$. Right: maximum gap over all arbitrage-free prices as a function of the strike; log-strikes $k$ and $-k$ produce the same gap.}
\label{fig:iv}
\end{figure}

Consider first strike $K=1.2\,F$ and price $c=0.05$. The initial point is $w_0=0.19988$, and Table~\ref{tab:steps} lists the bounds after $n$ evaluations of the Black--Scholes price. Two evaluations yield four exact decimal digits, and three yield sixteen.

Figure~\ref{fig:iv} displays the gap across other prices and strikes.
\begin{itemize}
\item \emph{All prices.} The bounds are tighter for larger prices than for smaller ones. In the left panel, for $n=1$, the bounds of Choi, Huh, and Su are tighter than ours except at very small prices; for $n=2$, ours are tighter everywhere except in a narrow neighborhood of $c=0.17$, where those of Choi, Huh, and Su are nearly exact.
\item \emph{All strikes.} In the right panel, the curves flatten as $K\to F$ and decrease for extreme strikes; the largest gaps occur for $K$ close to $F$ and extremely small prices. The panel uses $21$ log-strikes $k$ from $10^{-3}$ to $10^2$, equally spaced on the logarithmic scale, and $65$ prices for each of them, with $d_1$ between $-32$ and $5.6$. Over this grid, the largest gaps observed are $2.1\,\%$, $0.97\cdot10^{-3}\,\%$, and $6.4\cdot10^{-14}\,\%$ for $n=2,3,4$. For $n=1$ the gap can approach $100\,\%$, but only at extremely small prices; whenever $\bar c\ge0.1\,\%$, the largest gaps are about $41\,\%$, $0.48\,\%$, and $1.8\cdot10^{-6}\,\%$ for $n=1,2,3$.
\end{itemize}

\subsection{Convergence as \texorpdfstring{$n$}{n} grows}\label{subsec:conv}

\begin{table}[!htb]
\centering
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}cllll@{}}
\toprule
$n$ & Lower bound & Upper bound & Gap & Guaranteed \\
\midrule
\multicolumn{5}{@{}l}{\emph{Implied volatility $v(k,c)$, $K/F=1.2$, $c=0.05$}} \\
$1$ & $0.26317$ & $0.30093$ & $1.4\cdot10^{-1}$ & \\
$2$ & $\mathbf{0.2876}415$ & $\mathbf{0.2876}462$ & $1.6\cdot10^{-5}$ & \\
$3$ & $\mathbf{0.2876451279173147}15$ & $\mathbf{0.2876451279173147}20$ & $1.5\cdot10^{-17}$ & \\
$4$ & \multicolumn{2}{l}{the first $52$ decimals are the same} & $1.3\cdot10^{-53}$ & \\
\addlinespace
\multicolumn{5}{@{}l}{\emph{Median of the inverse Gaussian distribution, $\mu=\lambda=1$}} \\
$0$ & $\mathbf{0.67}526$ & $\mathbf{0.67}643$ & $1.7\cdot10^{-3}$ & $10^{-2}$ \\
$1$ & $\mathbf{0.675841}07$ & $\mathbf{0.675841}31$ & $3.4\cdot10^{-7}$ & $10^{-6}$ \\
$2$ & $\mathbf{0.6758413056952391191}82$ & $\mathbf{0.6758413056952391191}88$ & $7.6\cdot10^{-21}$ & $10^{-18}$ \\
$3$ & \multicolumn{2}{l}{the first $60$ decimals are the same} & $9.1\cdot10^{-62}$ & $10^{-54}$ \\
\addlinespace
\multicolumn{5}{@{}l}{\emph{Median of the gamma distribution, shape $p=2$}} \\
$0$ & $1.66666$ & $2.00000$ & $2.0\cdot10^{-1}$ & \\
$1$ & $\mathbf{1.67}834$ & $\mathbf{1.67}919$ & $5.0\cdot10^{-4}$ & $6.1\cdot10^{-3}$ \\
$2$ & $\mathbf{1.6783469900}16$ & $\mathbf{1.6783469900}41$ & $1.4\cdot10^{-11}$ & $2.2\cdot10^{-7}$ \\
$3$ & \multicolumn{2}{l}{the first $33$ decimals are the same} & $3.5\cdot10^{-34}$ & $1.1\cdot10^{-20}$ \\
\bottomrule
\end{tabular}
\caption{Bounds after $n$ steps. Digits shared by both bounds appear in bold. The final column lists the \emph{a priori} guarantee from Theorem~\ref{thm:ig-bounds} or~\eqref{eq:gig-errors}. Theorem~\ref{thm:iv-bounds} provides the exact bracket width~\eqref{eq:KL} after each step, rather than an \emph{a priori} bound.}
\label{tab:steps}
\end{table}

In all three examples of Table~\ref{tab:steps}, the number of exact digits roughly triples at each step. For the inverse Gaussian distribution, accuracy jumps from $2$ digits to $6$, $19$, and $60$. Here the guaranteed column holds uniformly over all $\mu,\lambda>0$; the largest gaps across all values of $\lambda/\mu$ are approximately $2.6\cdot10^{-3}$, $6.1\cdot10^{-7}$, $4.1\cdot10^{-20}$, and $1.3\cdot10^{-59}$ for $n=0,1,2,3$. These maxima are attained for $\lambda/\mu$ between $0.3$ and $0.5$, and the gap vanishes as $\lambda/\mu\to0$ or $\lambda/\mu\to\infty$ (Figure~\ref{fig:error}, right).

The fixed bounds of the literature do not depend on $n$. For the option of Table~\ref{tab:steps}, the gap is $133\,\%$ for Tehranchi and $3.5\,\%$ for Choi, Huh, and Su, whereas ours drops to $14\,\%$ after one evaluation and $0.0016\,\%$ after two. For the gamma distribution with $p=2$, the gap is $20\,\%$ for Chen--Rubin, $8.5\,\%$ for Lyon, and $1.5\,\%$ for the best combined fixed bounds (Lyon's lower bound and Berg--Pedersen's upper bound). Starting from the Chen--Rubin bracket, one step brings the gap to $0.05\,\%$. For $p>\frac13$, one may equally initialize from the best fixed bounds (which lie inside $[p-\frac13,p]$, where $F_X$ is concave), reducing the gap to $0.0017\,\%$ after one step and $6\cdot10^{-14}\,\%$ after two.

\subsection{The rational bounds for the inverse Gaussian distribution}

\begin{figure}[!htb]
\centering
\includegraphics[width=.66\textwidth]{figures/fig_rational.pdf}
\caption{Modulus of the relative error of the bounds for the median of $\IG(\mu,\lambda)$, in percent of the exact median (logarithmic scale). Solid curves: upper bounds. Dashed curves: lower bounds. Blue, with circles: Theorem~\ref{thm:ig-bounds} with $n=0$. Orange, without markers: the best bounds of Choi, Huh, and Su~\cite{ChoiHuhSu2024}.}
\label{fig:rational}
\end{figure}

For $n=0$, Theorem~\ref{thm:ig-bounds} produces two rational functions bracketing the median:
\[
\frac{\lambda}{u+\rho_+(u)}<m<\frac{\lambda}{u+\rho_-(u)},\qquad u=\frac\lambda\mu .
\]
Via~\eqref{eq:schadner}, existing implied-volatility bounds at relative price $\bar c=\frac12$ translate directly into bounds for this median, since $m=4\lambda/v^2$ at $k=2u$. Figure~\ref{fig:rational} compares the two sets of bounds.
\begin{itemize}
\item \emph{Error magnitude.} Our upper bound never overshoots by more than $0.21\,\%$, and our lower bound never undershoots by more than $0.10\,\%$. For Choi, Huh, and Su, errors reach $1.7\,\%$ on both sides near $\lambda/\mu=0.3$. The gap between our two rational bounds is at most $0.264\,\%$ (the analytic proof gives $0.28\,\%$; see~\eqref{eq:ratio}), whereas replacing $\rho_-$ and $\rho_+$ by the constants $\kappa$ and $\frac12$ allows the gap to reach $9.9\,\%$.
\item \emph{Extreme regimes.} As $\lambda/\mu\to0$ or $\lambda/\mu\to\infty$, all relative errors vanish. The upper bound of Choi, Huh, and Su is tighter than ours for $\lambda/\mu<0.030$ and for $\lambda/\mu>1.03$, and their lower bound for $\lambda/\mu>1.44$. Their bounds involve $\Phi$ and $\Phi^{-1}$ whereas ours are purely rational.
\item \emph{Sharpness of the constants.} For small $\lambda/\mu$ our lower bound tracks the median tightly, and for large $\lambda/\mu$ our upper bound does so; any tightening of $\beta_+$ or $\beta_-$ causes the corresponding bound to cross the median in its asymptotic regime.
\end{itemize}

\subsection{The whole family}\label{subsec:family}

\begin{figure}[!htb]
\centering
\includegraphics[width=\textwidth]{figures/fig_family.pdf}
\caption{Left: median of $\GIG(p,\omega,\omega)$, with the unique case admitting an explicit formula ($p=0$) highlighted in orange. Center: gap between the bounds of Theorem~\ref{thm:gig-bounds} for $n=0$ (dashed) and $n=1$ (solid). Right: gap for the gamma median; Chen and Rubin~\cite{ChenRubin1986} (gray, corresponding to $n=0$), Lyon~\eqref{eq:lyon} (dotted), the best combined fixed bounds from $p-\frac13$, \eqref{eq:gamma-upper}, and~\eqref{eq:lyon} (orange, with a jump at $p=1$ where the second bound in~\eqref{eq:gamma-upper} enters), and Theorem~\ref{thm:gig-bounds} (blue).}
\label{fig:family}
\end{figure}

In the left panel of Figure~\ref{fig:family}, the only explicit median is the horizontal line $m=1$ at $p=0$. The curves for $p$ and $-p$ are reciprocal images of each other, because the medians of $\GIG(p,\omega,\omega)$ and $\GIG(-p,\omega,\omega)$ are reciprocals.

Because we are not aware of competing explicit bounds for the general $\GIG$ family, the central panel shows only Theorem~\ref{thm:gig-bounds}. For $n=0$, the worst gap occurs in the gamma limit $\omega\to0^+$: $200\,\%$, $50\,\%$, $20\,\%$, and $7\,\%$ for $p=\frac12,1,2,5$. For $n=1$, the maxima over $\omega$ drop to $12\,\%$, $1.1\,\%$, $0.18\,\%$, and $0.022\,\%$; a second step is useful when both $p$ and $\omega$ are small.

For the gamma distribution (right panel), the starting Chen--Rubin gap is $20\,\%$ at $p=2$ and $7.1\,\%$ at $p=5$. The fixed bounds~\eqref{eq:gamma-upper} and~\eqref{eq:lyon} are tighter, giving a combined gap of $1.5\,\%$ at $p=2$ and $0.23\,\%$ at $p=5$, with Berg--Pedersen's upper bound sharpest for large $p$. After one step of Theorem~\ref{thm:gig-bounds}, the gap drops to $0.05\,\%$ at $p=2$ and $0.0025\,\%$ at $p=5$, at the cost of evaluating the incomplete gamma function, which the fixed bounds avoid.

\appendix

\section{Complex analysis}\label{app:complex}

\subsection{Analytic functions, zeros and poles}\label{app:analytic}

A function of a complex variable is \emph{analytic} in a domain if near each point $x_0$ it equals a convergent power series $\sum_{n\ge0}a_n(x-x_0)^n$. Polynomials, $\exp$, $\sin$, and $\Phi$ are analytic on $\mathbb C$, while $\frac1x$ and $\log x$ are analytic near every $x_0\ne0$. A nonzero analytic function has \emph{isolated} zeros: if $a_\nu$ is the first nonzero coefficient at $x_0$, then the function behaves like $a_\nu(x-x_0)^\nu$ and cannot vanish for $x\ne x_0$ sufficiently close to $x_0$. Consequently, two analytic functions that agree on any nondegenerate interval coincide throughout their common connected domain.

If finitely many negative powers of $x-x_0$ appear in the Laurent series, $x_0$ is a \emph{pole}. A function analytic except for isolated poles is \emph{meromorphic}; in particular, the quotient of two analytic functions is meromorphic.

\subsection{Cauchy's formula}\label{app:cauchy}

Let $\mathcal C$ be a circle, and let $\mathcal K$ be analytic inside $\mathcal C$ and continuous on $\mathcal C$. For every point $m$ strictly inside $\mathcal C$,
\[
\oint_{\mathcal C}\frac{\mathcal K(x)}{x-m}\dd x=2\pi i\,\mathcal K(m).
\]
Values on the boundary circle thus determine values inside the disk. Section~\ref{sec:exact} uses this to isolate a zero. If $H$ has a unique zero $m$ in the disk and $H'(m)\ne0$, then $H(x)=(x-m)/\mathcal K(x)$ with $\mathcal K$ analytic, so Cauchy's formula gives
\[
\oint_{\mathcal C}\frac{\mathrm dx}{H(x)}=2\pi i\,\mathcal K(m),\qquad
\oint_{\mathcal C}\frac{x\dd x}{H(x)}=2\pi i\,m\,\mathcal K(m).
\]
Taking the quotient cancels the unknown factor $\mathcal K(m)$ and recovers $m$. To apply this formula, one needs a certified circle enclosing $m$ and no other zero of $H$.

\section*{Declarations}

\paragraph{Code and data availability.}
No data were used. The manuscript source and the program \texttt{make\_figures.py} producing the figures and numerical illustrations are available in the repository
\url{https://github.com/AdrienPortier/implied-volatility-gig-bounds}.

\paragraph{Funding.}
This work received no external funding.

\paragraph{Use of AI tools.}
Claude Opus~5.6 (Anthropic) assisted in the preparation of this work, including the proofs, the programs and the text. The author assumes responsibility for all content.


\begin{thebibliography}{99}

\bibitem{Alm2003}
S.~E.~Alm,
\emph{Monotonicity of the difference between median and mean of gamma distributions and of a related Ramanujan sequence},
Bernoulli \textbf{9} (2003), 351--371.

\bibitem{Alzer2005}
H.~Alzer,
\emph{Proof of the Chen--Rubin conjecture},
Proc. Roy. Soc. Edinburgh Sect. A \textbf{135} (2005), 677--688.

\bibitem{BentataYor2008}
A.~Bentata and M.~Yor,
\emph{From {B}lack--{S}choles and {D}upire formulae to last passage times of local martingales. {P}art {A}: The infinite time horizon},
preprint (2008), \texttt{arXiv:0806.0239}.

\bibitem{BergPedersen2006}
C.~Berg and H.~L.~Pedersen,
\emph{The Chen--Rubin conjecture in a continuous setting},
Methods Appl. Anal. \textbf{13} (2006), 63--88, \texttt{arXiv:math/0411282}.

\bibitem{BergPedersen2008}
C.~Berg and H.~L.~Pedersen,
\emph{Convexity of the median in the gamma distribution},
Ark. Mat. \textbf{46} (2008), 1--6, \texttt{arXiv:math/0609442}.

\bibitem{Birnbaum1942}
Z.~W.~Birnbaum,
\emph{An inequality for {M}ill's ratio},
Ann. Math. Statist. \textbf{13} (1942), 245--246.

\bibitem{BlackScholes1973}
F.~Black and M.~Scholes,
\emph{The pricing of options and corporate liabilities},
J. Polit. Econ. \textbf{81} (1973), 637--654.

\bibitem{BurnistonSiewert1973}
E.~E.~Burniston and C.~E.~Siewert,
\emph{The use of {R}iemann problems in solving a class of transcendental equations},
Proc. Cambridge Philos. Soc. \textbf{73} (1973), 111--118.

\bibitem{ChenRubin1986}
J.~Chen and H.~Rubin,
\emph{Bounds for the difference between median and mean of gamma and Poisson distributions},
Statist. Probab. Lett. \textbf{4} (1986), 281--283.

\bibitem{Choi1994}
K.~P.~Choi,
\emph{On the medians of gamma distributions and an equation of Ramanujan},
Proc. Amer. Math. Soc. \textbf{121} (1994), 245--251.

\bibitem{ChoiHuhSu2024}
J.~Choi, J.~Huh, and N.~Su,
\emph{Tighter `uniform bounds for {B}lack--{S}choles implied volatility' and the applications to root-finding},
Oper. Res. Lett. \textbf{57} (2024), 107189, \texttt{arXiv:2302.08758}.

\bibitem{DelvesLyness1967}
L.~M.~Delves and J.~N.~Lyness,
\emph{A numerical method for locating the zeros of an analytic function},
Math. Comp. \textbf{21} (1967), 543--560.

\bibitem{GauntMerkle2021}
R.~E.~Gaunt and M.~Merkle,
\emph{On bounds for the mode and median of the generalized hyperbolic and related distributions},
J. Math. Anal. Appl. \textbf{493} (2021), 124508, \texttt{arXiv:2002.01884}.

\bibitem{GauntOuimet2026}
R.~E.~Gaunt and F.~Ouimet,
\emph{Bounds for the median of the generalized hyperbolic and related distributions},
preprint (2026), \texttt{arXiv:2609.20212}.

\bibitem{Gerhold2013}
S.~Gerhold,
\emph{Can there be an explicit formula for implied volatility?},
Appl. Math. E-Notes \textbf{13} (2013), 17--24, \texttt{arXiv:1211.4978}.

\bibitem{GinerSmyth2016}
G.~Giner and G.~K.~Smyth,
\emph{statmod: probability calculations for the inverse {G}aussian distribution},
The R Journal \textbf{8} (2016), no.~1, 339--351, \texttt{arXiv:1603.06687}.

\bibitem{Jackel2015}
P.~J\"ackel,
\emph{Let's be rational},
Wilmott \textbf{2015} (2015), 40--53.

\bibitem{Jorgensen1982}
B.~J{\o}rgensen,
\emph{Statistical Properties of the Generalized Inverse Gaussian Distribution},
Lecture Notes in Statistics \textbf{9}, Springer, New York, 1982.

\bibitem{LeFloch2026}
F.~Le~Floc'h,
\emph{Faster monotone implied volatility solver},
preprint (2026), \texttt{arXiv:2605.22427}.

\bibitem{Lyon2021}
R.~F.~Lyon,
\emph{On closed-form tight bounds and approximations for the median of a gamma distribution},
PLoS ONE \textbf{16} (2021), e0251626.

\bibitem{Lyon2023}
R.~F.~Lyon,
\emph{Tight bounds for the median of a gamma distribution},
PLoS ONE \textbf{18} (2023), e0288601.

\bibitem{Lyon2026}
R.~F.~Lyon,
\emph{Analytic and optimized approximations to the median of the gamma distribution},
preprint (2026), \texttt{arXiv:2611.14429}.

\bibitem{MadanRoynetteYor2008}
D.~Madan, B.~Roynette, and M.~Yor,
\emph{Option prices as probabilities},
Finance Res. Lett. \textbf{5} (2008), 79--87.

\bibitem{Portier2026nonexistence}
A.~Portier,
\emph{No Explicit Formula for {B}lack--{S}choles Implied Volatility or Generalized Inverse {G}aussian Quantiles},
Hexagon (2026), \url{https://hexagonmath.org/2612.08905v1}.

\bibitem{Sampford1953}
M.~R.~Sampford,
\emph{Some inequalities on {M}ill's ratio and related functions},
Ann. Math. Statist. \textbf{24} (1953), 130--132.

\bibitem{Schadner2026a}
W.~Schadner,
\emph{An explicit solution to {B}lack--{S}choles implied volatility},
preprint (2026), \texttt{arXiv:2604.24480}.

\bibitem{Schadner2026b}
W.~Schadner,
\emph{A general technique for explicit quantile representations},
preprint (2026), \texttt{arXiv:2611.06459}.

\bibitem{Shuster1968}
J.~Shuster,
\emph{On the inverse Gaussian distribution function},
J. Amer. Statist. Assoc. \textbf{63} (1968), 1514--1516.

\bibitem{Tehranchi2016}
M.~R.~Tehranchi,
\emph{Uniform bounds for {B}lack--{S}choles implied volatility},
SIAM J. Financial Math. \textbf{7} (2016), 893--916, \texttt{arXiv:1512.06812}.

\bibitem{Ullisch2020}
I.~Ullisch,
\emph{A closed-form solution to the geometric goat problem},
Math. Intelligencer \textbf{42} (2020), no.~3, 12--16.

\bibitem{Zeilberger1990}
D.~Zeilberger,
\emph{A holonomic systems approach to special functions identities},
J. Comput. Appl. Math. \textbf{32} (1990), 321--368.

\end{thebibliography}
\end{document}